\documentclass[11pt,a4paper]{article}
\makeatletter
\gdef\@fpheader{Prepared for submission to JHEP}
\gdef\@journal{jhep}

\newif\ifnotoc\notocfalse
\newif\ifemailadd\emailaddfalse
\newif\iftoccontinuous\toccontinuousfalse
\newif\ifnatbibsort\natbibsorttrue

\RequirePackage{amsmath}
\RequirePackage{amssymb}
\RequirePackage{epsfig}
\RequirePackage{graphicx}
\ifnatbibsort\RequirePackage[numbers,sort&compress]{natbib}\else\RequirePackage[numbers,compress]{natbib}\fi
\RequirePackage[colorlinks=true
  ,urlcolor=blue
  ,anchorcolor=blue
  ,citecolor=blue
  ,filecolor=blue
  ,linkcolor=blue
  ,menucolor=blue
  ,pagecolor=blue
  ,linktocpage=true
  ,pdfproducer=medialab
  ,pdfa=true
]{hyperref}

\def\@subheader{\@empty}
\def\@keywords{\@empty}
\def\@abstract{\@empty}
\def\@xtum{\@empty}
\def\@dedicated{\@empty}
\def\@arxivnumber{\@empty}
\def\@collaboration{\@empty}
\def\@collaborationImg{\@empty}
\def\@proceeding{\@empty}
\def\@preprint{\@empty}

\newcommand{\subheader}[1]{\gdef\@subheader{#1}}
\newcommand{\keywords}[1]{\if!\@keywords!\gdef\@keywords{#1}\else%
\PackageWarningNoLine{\jname}{Keywords already defined.\MessageBreak Ignoring last definition.}\fi}
\renewcommand{\abstract}[1]{\gdef\@abstract{#1}}
\newcommand{\dedicated}[1]{\gdef\@dedicated{#1}}
\newcommand{\arxivnumber}[1]{\gdef\@arxivnumber{#1}}
\newcommand{\proceeding}[1]{\gdef\@proceeding{#1}}
\newcommand{\xtumfont}[1]{\textsc{#1}}
\newcommand{\correctionref}[3]{\gdef\@xtum{\xtumfont{#1} \href{#2}{#3}}}
\newcommand\jname{JHEP}

\newcommand\preprint[1]{\gdef\@preprint{\hfill #1}}

\newcommand\note[2][]{%
\if!#1!%
\stepcounter{footnote}\footnotetext{#2}%
\else%
{\renewcommand\thefootnote{#1}%
\footnotetext{#2}}%
\fi}

\newtoks\auth@toks
\renewcommand{\author}[2][]{%
  \if!#1!%
    \auth@toks=\expandafter{\the\auth@toks#2\ }%
  \else
    \auth@toks=\expandafter{\the\auth@toks#2$^{#1}$\ }%
  \fi
}

\newtoks\affil@toks\newif\ifaffil\affilfalse
\newcommand{\affiliation}[2][]{%
\affiltrue
  \if!#1!%
    \affil@toks=\expandafter{\the\affil@toks{\item[]#2}}%
  \else
    \affil@toks=\expandafter{\the\affil@toks{\item[$^{#1}$]#2}}%
  \fi
}

\newtoks\email@toks\newcounter{email@counter}%
\newcommand{\emailAdd}[1]{%
\emailaddtrue%
\ifnum\theemail@counter>0\email@toks=\expandafter{\the\email@toks, \@email{#1}}%
\else\email@toks=\expandafter{\the\email@toks\@email{#1}}%
\fi\stepcounter{email@counter}}
\newcommand{\@email}[1]{\href{mailto:#1}{\tt #1}}

\newcommand*\collaboration[1]{\gdef\@collaboration{#1}}
\newcommand*\collaborationImg[2][]{\gdef\@collaborationImg{#2}}

\newcommand\afterLogoSpace{\smallskip}
\newcommand\afterSubheaderSpace{\vskip3pt plus 2pt minus 1pt}
\newcommand\afterProceedingsSpace{\vskip21pt plus0.4fil minus15pt}
\newcommand\afterTitleSpace{\vskip23pt plus0.06fil minus13pt}
\newcommand\afterRuleSpace{\vskip23pt plus0.06fil minus13pt}
\newcommand\afterCollaborationSpace{\vskip3pt plus 2pt minus 1pt}
\newcommand\afterCollaborationImgSpace{\vskip3pt plus 2pt minus 1pt}
\newcommand\afterAuthorSpace{\vskip5pt plus4pt minus4pt}
\newcommand\afterAffiliationSpace{\vskip3pt plus3pt}
\newcommand\afterEmailSpace{\vskip16pt plus9pt minus10pt\filbreak}
\newcommand\afterXtumSpace{\par\bigskip}
\newcommand\afterAbstractSpace{\vskip16pt plus9pt minus13pt}
\newcommand\afterKeywordsSpace{\vskip16pt plus9pt minus13pt}
\newcommand\afterArxivSpace{\vskip3pt plus0.01fil minus10pt}
\newcommand\afterDedicatedSpace{\vskip0pt plus0.01fil}
\newcommand\afterTocSpace{\bigskip\medskip}
\newcommand\afterTocRuleSpace{\bigskip\bigskip}
\newlength{\affiliationsSep}
\newcommand\beforetochook{\pagestyle{myplain}\pagenumbering{roman}}

\DeclareFixedFont\trfont{OT1}{phv}{b}{sc}{11}

\renewcommand\maketitle{
\pagestyle{empty}
\thispagestyle{titlepage}
\setcounter{page}{0}
\noindent{\small\scshape\@fpheader}\@preprint\par
\afterLogoSpace
\if!\@subheader!\else\noindent{\trfont{\@subheader}}\fi
\afterSubheaderSpace
\if!\@proceeding!\else\noindent{\sc\@proceeding}\fi
\afterProceedingsSpace
{\LARGE\flushleft\sffamily\bfseries\@title\par}
\afterTitleSpace
\hrule height 1.5\p@%
\afterRuleSpace
\if!\@collaboration!\else
{\Large\bfseries\sffamily\raggedright\@collaboration}\par
\afterCollaborationSpace
\fi
\if!\@collaborationImg!\else
{\normalsize\bfseries\sffamily\raggedright\@collaborationImg}\par
\afterCollaborationImgSpace
\fi
{\bfseries\raggedright\sffamily\the\auth@toks\par}
\afterAuthorSpace
\ifaffil\begin{list}{}{%
\setlength{\leftmargin}{0.28cm}%
\setlength{\labelsep}{0pt}%
\setlength{\itemsep}{\affiliationsSep}%
\setlength{\topsep}{-\parskip}}
\itshape\small%
\the\affil@toks
\end{list}\fi
\afterAffiliationSpace
\ifemailadd 
\noindent\hspace{0.28cm}\begin{minipage}[l]{.9\textwidth}
\begin{flushleft}
\textit{E-mail:} \the\email@toks
\end{flushleft}
\end{minipage}
\else 
\PackageWarningNoLine{\jname}{E-mails are missing.\MessageBreak Plese use \protect\emailAdd\space macro to provide e-mails.}
\fi
\afterEmailSpace
\if!\@xtum!\else\noindent{\@xtum}\afterXtumSpace\fi
\if!\@abstract!\else\noindent{\renewcommand\baselinestretch{.9}\textsc{Abstract:}}\ \@abstract\afterAbstractSpace\fi
\if!\@keywords!\else\noindent{\textsc{Keywords:}} \@keywords\afterKeywordsSpace\fi
\if!\@arxivnumber!\else\noindent{\textsc{ArXiv ePrint:}} \href{https://arxiv.org/abs/\@arxivnumber}{\@arxivnumber}\afterArxivSpace\fi
\if!\@dedicated!\else\vbox{\small\it\raggedleft\@dedicated}\afterDedicatedSpace\fi
\ifnotoc\else
\iftoccontinuous\else\newpage\fi
\beforetochook\hrule
\tableofcontents
\afterTocSpace
\hrule
\afterTocRuleSpace
\fi
\setcounter{footnote}{0}
\pagestyle{myplain}\pagenumbering{arabic}
} 

\renewcommand{\baselinestretch}{1.1}\normalsize
\divide\@tempdima\baselineskip
\@tempcnta=\@tempdima
\skip\@mpfootins = \skip\footins
\renewcommand{\@dotsep}{10000}

\newcommand\ps@myplain{
\pagenumbering{arabic}
\renewcommand\@oddfoot{\hfill-- \thepage\ --\hfill}
\renewcommand\@oddhead{}}
\let\ps@plain=\ps@myplain

\newcommand\ps@titlepage{\renewcommand\@oddfoot{}\renewcommand\@oddhead{}}

\numberwithin{equation}{section}

\renewcommand\section{\@startsection{section}{1}{\z@}%
                                   {-3.5ex \@plus -1.3ex \@minus -.7ex}%
                                   {2.3ex \@plus.4ex \@minus .4ex}%
                                   {\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
                                   {-2.3ex\@plus -1ex \@minus -.5ex}%
                                   {1.2ex \@plus .3ex \@minus .3ex}%
                                   {\normalfont\normalsize\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
                                   {-2.3ex\@plus -1ex \@minus -.5ex}%
                                   {1ex \@plus .2ex \@minus .2ex}%
                                   {\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
                                   {1.75ex \@plus1ex \@minus.2ex}%
                                   {-1em}%
                                   {\normalfont\normalsize\bfseries}}
\renewcommand\subparagraph{\@startsection{subparagraph}{5}{\z@}%
                                   {1.75ex \@plus1ex \@minus .2ex}%
                                   {-1em}%
                                   {\normalfont\normalsize\itshape}}

\def\fnum@figure{\textbf{\figurename\nobreakspace\thefigure}}
\def\fnum@table{\textbf{\tablename\nobreakspace\thetable}}

\long\def\@makecaption#1#2{%
  \vskip\abovecaptionskip
  \sbox\@tempboxa{\small #1. #2}%
  \ifdim \wd\@tempboxa >\hsize
    \small #1. #2\par
  \else
    \global \@minipagefalse
    \hb@xt@\hsize{\hfil\box\@tempboxa\hfil}%
  \fi
  \vskip\belowcaptionskip}

\renewenvironment{thebibliography}[1]{%
\begin{oldthebibliography}{#1}%
\small%
\raggedright%
\setlength{\itemsep}{5pt plus 0.2ex minus 0.05ex}%
}%
{%
\end{oldthebibliography}%
}
\makeatother
\usepackage{amsthm}
\usepackage{mathtools}
\usepackage{microtype}
\usepackage{hyperref}
\makeatletter
\renewcommand{\@fpheader}{}
\makeatother
\renewcommand{\afterLogoSpace}{}
\renewcommand{\afterProceedingsSpace}{\vspace*{0.65cm}}
\renewcommand{\afterRuleSpace}{\vspace{24pt}}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdfborder={0 0 0},pdfsubject={Existence, positive measures and finite crossing tests}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\toccontinuoustrue
\renewcommand{\beforetochook}{\vspace{2.2em}\thispagestyle{empty}}
\renewcommand{\afterTocRuleSpace}{\clearpage}
\pdftrailerid{}
\makeatletter
\renewcommand{\beforetochook}{\vspace{1.45em}\pagenumbering{roman}\pagestyle{empty}}
\renewcommand{\l@section}{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\let\WTcontents\tableofcontents
\renewcommand{\tableofcontents}{\begingroup\small\setlength{\parskip}{0pt}\WTcontents\endgroup}
\title{Compactness and a closed discrete counterexample in the conformal bootstrap}
\author{Wentao Zeng}
\affiliation{School of Mathematical Sciences, Capital Normal University}
\emailAdd{2240502162@cnu.edu.cn}
\abstract{We study finite derivative tests for positive scalar
crossing in integer dimension at least three. On closed
spectral sets compatible with shortening, bounded central
mass yields a subsequential solution with normally convergent
radial expansion. A finite derivative bound on the mass exists
exactly when there is no nonzero positive homogeneous solution.
For external dimension $15/2$ in three or four dimensions,
every finite order is feasible on twists $6,8,10,\ldots$,
but the full equation has no normalized solution there.
We prove two-sided exponential estimates for the cost of
the finite problems and classify six even-twist lattices in
four dimensions.}
\hypersetup{pdfauthor={Wentao Zeng},pdftitle={Compactness and a closed discrete counterexample in the conformal bootstrap},pdfsubject={Mathematical physics}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{floorleftbig}{230A}
  \pdfglyphtounicode{floorleftBig}{230A}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorleftBigg}{230A}
  \pdfglyphtounicode{floorrightbig}{230B}
  \pdfglyphtounicode{floorrightBig}{230B}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{floorrightBigg}{230B}
  \pdfglyphtounicode{ceilingleftbig}{2308}
  \pdfglyphtounicode{ceilingleftBig}{2308}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightbig}{2309}
  \pdfglyphtounicode{ceilingrightBig}{2309}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{bracerightbigg}{007D}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{angbracketleftbig}{27E8}
  \pdfglyphtounicode{angbracketleftBig}{27E8}
  \pdfglyphtounicode{angbracketleftbigg}{27E8}
  \pdfglyphtounicode{angbracketleftBigg}{27E8}
  \pdfglyphtounicode{angbracketrightbig}{27E9}
  \pdfglyphtounicode{angbracketrightBig}{27E9}
  \pdfglyphtounicode{angbracketrightbigg}{27E9}
  \pdfglyphtounicode{angbracketrightBigg}{27E9}
  \pdfglyphtounicode{slashbig}{002F}
  \pdfglyphtounicode{slashBig}{002F}
  \pdfglyphtounicode{slashbigg}{002F}
  \pdfglyphtounicode{slashBigg}{002F}
  \pdfglyphtounicode{backslashbig}{005C}
  \pdfglyphtounicode{backslashBig}{005C}
  \pdfglyphtounicode{backslashbigg}{005C}
  \pdfglyphtounicode{backslashBigg}{005C}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbigg}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{contintegraltext}{222E}
  \pdfglyphtounicode{contintegraldisplay}{222E}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{unionmultitext}{2A04}
  \pdfglyphtounicode{unionmultidisplay}{2A04}
  \pdfglyphtounicode{unionsqtext}{2A06}
  \pdfglyphtounicode{unionsqdisplay}{2A06}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
  \pdfglyphtounicode{logicalortext}{22C1}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{coproducttext}{2210}
  \pdfglyphtounicode{coproductdisplay}{2210}
  \pdfglyphtounicode{circledottext}{2A00}
  \pdfglyphtounicode{circledotdisplay}{2A00}
  \pdfglyphtounicode{circleplustext}{2A01}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circlemultiplytext}{2A02}
  \pdfglyphtounicode{circlemultiplydisplay}{2A02}
\fi
\begin{document}
\maketitle

\section{Introduction}\label{sec:1}
Suppose that, for every $N$, a positive spectrum satisfies crossing
through derivative order $N$. Must one spectrum satisfy the entire
equation? The answer depends on whether the spectral mass can be
controlled where the derivatives are taken. Even a fixed discrete
list of unitary representations and an identity coefficient equal
to one do not by themselves give this control.

The numerical conformal bootstrap uses positivity to exclude
spectra \cite{RRTV,Review}. Recent work certifies exclusions for
continuous parameter regions with errors on the blocks and all
spins included \cite{Reehorst}. Strict feasibility for polynomial
matrix programs has its own theory \cite{Slater}. On the other
side of the problem, extremal functionals and flows reconstruct
candidate spectra from saturating constraints \cite{EFM,Flows,NewFlows}.
In one dimension analytic functionals give exact extremal results
and complete equations \cite{MP1,MP2}. Her\v cek and Levine
\cite{HL} prove primal attainment for a feasible gapped
one-dimensional OPE maximization problem and establish zero
duality gap in a Bergman space formulation. They raise the question
of convergence of the derivative truncations, as well as extensions
to higher dimensions and mixed correlators.

A positive primary measure suggests a generalized moment problem.
Projective limits and moment relaxations have powerful convergence
theorems under tightness, consistency or compact semialgebraic
hypotheses \cite{IKKM,GM,HMS}. In the bootstrap the crossing
coordinates are differences, the label space is unbounded, and
the spectra used at successive orders need have no relation.
The usual OPE convergence theorems \cite{PRER,HR} concern a given
correlator. Here one has to recover that correlator from a sequence
that can diverge even at nearby Euclidean points.

Our main positive result is theorem~\ref{3}. A diagonal
odd jet is a falling factorial moment with a bounded negative
part. Its positive part controls all lower jets, including angular
derivatives. In the limit the odd moments also recover exponential
integrability. We give a positive cutoff construction with a
residual estimate in proposition~\ref{4}. Under the
homogeneous criterion of theorem~\ref{6}, optimal
values of finite derivative problems converge, and finite
functionals approximate the exact dual value. Attainment of
that value by a finite functional can fail.

The main counterexample, theorem~\ref{14}, uses ordinary
unitary blocks in dimensions three and four. Its permitted twists
are $6,8,10,\ldots$ and its external dimension is $15/2$.
A strictly positive homogeneous solution absorbs every finite
inhomogeneous test after a finite change of weights. The identity
nevertheless forces a lightcone limit incompatible with the
permitted powers. Proposition~\ref{16} gives two-sided exponential
bounds on the cost of finite feasibility, by comparing two bidiscs
of analyticity and constructing an explicit radial interpolation.
Corollary~\ref{18} allows
several external fields and a fixed common stress Ward matrix.
Theorem~\ref{19} gives a complete classification
for the four-dimensional lattices of even twists starting at
$2,4,\ldots,12$. Other failures occur through open
spectral conditions or a missing limit at a shortening pole.
Sections~\ref{sec:4} and \ref{sec:5} analyze these
examples using a rigidity theorem at the generalized free twist
threshold. We use the double discontinuity of \cite{CH} together
with positivity on the first sheet. We distinguish this argument
from inversion and dispersive proposals for extremal twist bounds
\cite{PSZ,CHMRS}.

A useful way to separate the hypotheses is to consider three
questions about a sequence of finite witnesses. Can its central
mass remain bounded? Does every such sequence have bounded mass?
Can the residual control the distance to a solution in a chosen
norm? Theorems~\ref{3} and~\ref{6} distinguish the first
two questions. Section~\ref{sec:7} exhibits the obstruction
to a general affirmative answer to the third.

We concentrate on the scalar problem. We keep the common
stress matrix in corollary~\ref{18} to show which part of
the counterexample survives the imposition of mixed data.
The normalization matters here. Dividing by a diverging central
value sends the prescribed identity coefficient to zero. Thus a
nonzero normalized limit can solve the homogeneous equation even
when the equation with identity coefficient one has no solution. The cost bounds proved below use all sufficiently high derivative orders. The finite certificates in the appendix have a separate role.

\section{Compactness from odd derivatives}\label{sec:2}

\subsection{The measure at the symmetric point}

Take integer $d\geq3$, $\nu=(d-2)/2$, a real identical scalar of
dimension $a\geq\nu$, and $q=2a$. Use independent variables $z,w$,
with $u=zw$, $v=(1-z)(1-w)$. We normalize the primary block
$g_\lambda$, $\lambda=(\Delta,\ell)$, to start with
$(zw)^{\Delta/2}$ times the Gegenbauer polynomial of degree $\ell$
at $(z+w)/(2\sqrt{zw})$, divided by its value at one. Write
\begin{align}
 z&=(1+s+t)/2,\qquad w=(1+s-t)/2,\qquad *= (1/2,1/2),\nonumber\\
 G&=c+\int_S g_\lambda\,d\mu(\lambda),\qquad
 H=(4zw)^{-a}G . \label{2.1}
\end{align}
Usually $c=1$. We use $c=0$ for the homogeneous problem. The measure
is positive and Borel. The allowed set $S$ has scalars $\Delta>\nu$
and even spins $\ell\geq2$ with $\Delta\geq\ell+2\nu$.
A scalar exactly at $\nu$ has a null Laplacian and cannot have a
nonzero three-point coefficient with two identical scalars. Indeed
acting with the Laplacian on the corresponding power law with one
external point at infinity gives a nonzero multiple of
$\nu(\nu-2\nu)$. Conserved blocks are taken in the unitary quotient.

Define $J_N(G)$ to consist of the Taylor coefficients of $H$ of odd
total degree at most $N$ in $s,t$. One may omit odd powers of $t$.
Equivalently these are jets of the crossing difference up to a factor
of two. Write $J$ for all these coordinates. A finite test always
uses absolutely integrable block actions and finite central mass.
In particular the hypotheses below can be tested with finite spectra.
A full solution has normal OPE convergence in the interior radial
domain and satisfies $H(s,t)=H(-s,-t)$ on the common Euclidean
domain. Even spins impose the other identical-field permutation.
All analytic continuations use the branches from positive real
cross-ratios.

Put
\begin{equation}\label{2.2}
 \rho(z)=\frac{1-\sqrt{1-z}}{1+\sqrt{1-z}},\qquad
 Z(r)=\frac{4r}{(1+r)^2},\qquad r_*=\rho(1/2)=3-2\sqrt2 .
\end{equation}
Our basic variables are
\[
 W_r(\lambda)=g_\lambda(Z(r),Z(r)),\qquad W=W_{r_*},\qquad
 \widehat g_\lambda=g_\lambda/W(\lambda).
\]
Write $d\omega=W\,d\mu$ and $M=c+\omega(S)$.
In this convention $W_r\geq (4r)^\Delta$. Its dependence on
descendants, especially at shortening, matters.

We recall two facts about unitary scalar blocks
\cite{DO2,HR,PRER,PQR}. In both the ordinary and the $\rho$ expansion,
a state at level $n$ has energy $E=\Delta+n$ and spin
$j\leq\ell+n$. The normalized angular polynomial is a positive
Fourier sum with modes $m=-j,-j+2,\ldots,j$, as follows by factoring
the Gegenbauer generating function. Thus the ordinary expansion is
a positive sum of
\begin{equation}\label{2.3}
 z^{(E+m)/2} w^{(E-m)/2}.
\end{equation}
In the radial expansion the corresponding powers are of $\rho(z)$
and $\rho(w)$, and only even levels occur. In either case
$E-|m|\geq\Delta-\ell$. Positivity follows by taking the squared
norms of projections of the two-field state in the respective frames.
It is a property of each unitary block, with no assumption of a CFT
realizing the input measure. Diagonal convergence at a larger radius
dominates absolute values and differentiated series on smaller
compact sets, away from branch points.

We require $S$ to be relatively closed in the indicated label space.
If the scalar labels approach $\nu$, adjoin an endpoint $e$ and call
the enlarged space $\widehat S$. For results giving a solution on $S$
we impose the additional condition
\begin{equation}\label{2.4}
 (\nu,0)\in\overline S\quad\Longrightarrow\quad (\nu+2,0)\in S .
\end{equation}
If there is no such approach set $\widehat S=S$. The topology is the
usual one in dimension and discrete in spin.

\begin{lemma}\label{1}
Every fixed jet of $\widehat g$ is continuous on $\widehat S$ when
$\widehat g_e=\widehat g_{(\nu+2,0)}$. The statement also holds for the
ordinary series with any fixed polynomial energy weight at $*$.
\end{lemma}

\begin{proof}
For later use allow external differences
$u_1=\Delta_2-\Delta_1$, $u_2=\Delta_3-\Delta_4$ in the standard
reduced block. The ordinary Casimir recursion
\cite{DO2,HR,Poles} starts with $A_{0,\ell}=1$. A state $(E,j)$
feeds $(E+1,j\pm1)$ with multipliers
\begin{align}
 \gamma^+&=\frac{j+2\nu}{2(j+\nu)}
       (E+j+u_1)(E+j+u_2),\nonumber\\
 \gamma^-&=\frac{j}{2(j+\nu)}
       (E-j-2\nu+u_1)(E-j-2\nu+u_2),\label{2.5}
\end{align}
divided by $C(E+1,j\pm1)-C(\Delta,\ell)$, where
$C(E,j)=E(E-d)+j(j+2\nu)$. Sum over incoming paths.
These factors follow by applying the degree-raising part of the
quadratic Casimir to the normalized angular polynomial. In particular
the extra terms relative to equal dimensions are
$(u_1+u_2)(z^2\partial_z+w^2\partial_w)+u_1u_2(z+w)/2$
in the raising operator with positive sign.

For $u_i=0$ the first downward step at the spinning bound has a
double zero over a simple zero and disappears. For a scalar
\begin{equation}\label{2.6}
 A_{2,0}=\frac{\Delta(\Delta-2\nu)^2}
                  {16(\nu+1)(\Delta-\nu)} .
\end{equation}
At $\Delta=\nu$ the only resonant positive level for a scalar is
$(2,0)$, since the denominator is $n(n-2)+j(j+2\nu)$.
For a spinning primary at its bound the minimum at $n\leq\ell$
occurs at $j=\ell-n$, giving $2n(n-1)$, and the minimum is positive
for $n>\ell$. The pole in \eqref{2.6} propagates precisely by the
recursion for $(\nu+2,0)$, which has the same Casimir.

For uniformity, on a compact set of labels and external dimensions
the sum of the absolute outgoing ratios at large $n$ is at most
$1+C_0/n$. Indeed the denominators are $n^2+j^2+O(n)$ uniformly
for $j\leq n+\ell$, and the weighted sum of the two squared leading
factors in \eqref{2.5} is $E^2+j^2+2\nu Ej/(j+\nu)$.
Bounded shifts change this by $O(n)$. Thus after removing the
simple pole the absolute level sums grow at most polynomially,
uniformly on compact parameter sets. The ordinary series converges
locally normally for $|z|,|w|<1$ with any fixed polynomial weight.
Division by the positive central value gives the assertion.
\end{proof}

A measure on $\widehat S$ is read on $S$ by moving its $\omega$-mass
at $e$ to $(\nu+2,0)$ before division by $W$. We call this operation
folding. A continuous test on the original labels that takes different
limiting values on these two copies need not survive this operation.

\subsection{Tail inequalities and analytic reconstruction}

At $*$ put the mass of each ordinary monomial of $G$ at $(E,m)$,
including $c$ at $(0,0)$. Denote the resulting measure by $P$. Its
total mass is $M$. The contribution of that monomial to $H$, divided
by its central value, is
\begin{equation}\label{2.7}
 (1+s+t)^{(E+m-q)/2}(1+s-t)^{(E-m-q)/2}.
\end{equation}
Write $d_n$ for the coefficient of $s^n$ at $t=0$. Thus
$d_n=\int \binom{E-q}{n}\,dP$. This notation uses the formal
integrated coefficient at a finite level.

\begin{lemma}\label{2}
For odd $n$ and $0\leq k<n$, let $B_n=\max(1,(q)_n/n!)$. For
$T>q+n-1$,
\begin{align}
 \int \left|\binom{E-q}{n}\right|\,dP
     &\leq 2B_n M+|d_n|,\label{2.8}\\
 \int_{E\geq T}(1+E)^k\,dP
     &\leq\frac{(1+T)^k n!}{(T-q-n+1)^n}(B_n M+|d_n|).
       \label{2.9}
\end{align}
The second bound holds also with $P,E$ on the left replaced by
$\omega,\Delta$.
\end{lemma}

\begin{proof}
For $-q\leq x\leq0$, $|\binom{x}{n}|\leq(q)_n/n!$.
For $0\leq x<n-1$, splitting the product at $l=\lfloor x\rfloor$
bounds its absolute numerator by $(l+1)!(n-l-1)!$.
For $x\geq n-1$ the binomial is nonnegative and at least
$(x-n+1)^n/n!$. Thus its negative part costs at most $B_n M$,
and its positive part at most $B_n M+|d_n|$. For $E\geq T$ the logarithmic derivative of the ratio
$(1+E)^k/(E-q-n+1)^n$ is
\[
       \frac{k}{1+E}-\frac{n}{E-q-n+1}<0 .
\]
Bound this ratio by its value at $T$ and integrate the lower
bound on the positive binomial part. This gives
\eqref{2.9}. For each primary with $\Delta\geq T$, the
conditional weights of its monomials sum to one and all their
energies satisfy $E\geq\Delta$. Replacing the conditional moment
by $(1+\Delta)^k$ can therefore only decrease the left side.
\end{proof}

\begin{theorem}\label{3}
Assume \eqref{2.4}. Let $c_i\geq0$ tend to $c$ and let
$N_i\to\infty$. Suppose that $M_i$ is bounded, and that for each
fixed coordinate the integrated jets $J_{N_i}(G_i)$ tend to zero.
Then a subsequence of $\omega_i$ converges weakly on $\widehat S$
with all polynomial moments in $\Delta$. Its limit, after folding,
gives a full solution with identity coefficient $c$. All fixed
block jets pass to this limit. For full solutions of bounded central
mass the convergence also holds locally normally in the radial
domain. Conversely a full solution admits positive finite spectra
on its allowed labels matching any finite list of integrable actions,
including $M$ and the indicated jets.
\end{theorem}

\begin{proof}
For any fixed $k$, choose an odd $n>k$ and discard the initial
indices before that test is used. Lemma~\ref{2} gives uniform
integrability at infinity for the $k$-th power. At finite truncation
with measures of infinite support, finiteness of the integrated
diagonal action is sufficient here. Its negative part is bounded
blockwise by $B_n W$, so Tonelli's theorem applies to the positive
part separately. The sets $\Delta\leq T$ are compact on $\widehat S$
by unitarity. Prokhorov's theorem \cite{Bill} now gives weak
convergence along a subsequence, with convergence of every fixed
polynomial moment. Each degree $k$ coefficient in \eqref{2.7} is
bounded by $C_{a,k}(1+E)^k$. Cut off in $\Delta$ by a continuous
function. The compact part passes by lemma~\ref{1}. For the
rest use \eqref{2.9} in $E$, including on the limit by lower
semicontinuity of the nonnegative conditional moments. This proves
all the jet identities. The limit has mass $M=\lim M_i$, after
passing to the same subsequence.

It remains to construct analytic functions. In the limit $d_n=0$
for every odd $n$. For $0<r<1$ the series
$\sum_{n\ {\rm odd}}r^n B_n$ converges. Use the identity
\begin{equation}\label{2.10}
 (1+r)^{E-q}=(1-r)^{E-q}
   +2\sum_{n\ {\rm odd}}r^n\binom{E-q}{n}
\end{equation}
and \eqref{2.8}. The first term is at most $(1-r)^{-q}$
and the series is absolutely integrable. Consequently
$\int(1+r)^E\,dP<\infty$ uniformly for full solutions of bounded
$M$ at each such $r$. The ordinary OPE therefore converges at every
real $z=w<1$ in $(0,1)$. Positivity and equality of the two
expansions of each block imply
\begin{equation}\label{2.11}
 c+\int W_R\,d\mu=G(Z(R),Z(R))<\infty\qquad(0<R<1).
\end{equation}
This gives normal radial convergence. The integrated jets are genuine
derivatives, so analytic uniqueness gives crossing, first at $*$
and then throughout the connected common domain on the Euclidean
sheet. The remaining permutation follows blockwise.

For a family of full solutions the bound in \eqref{2.11} is
uniform at every fixed $R<1$. Diagonal radial positivity gives
$W_r/W_R\leq(r/R)^\Delta$ for $r<R$. On compact label sets,
continuity at larger radii follows also by normal families from the
ordinary series on the positive diagonal and radial domination.
This proves the asserted local convergence. It also bounds
$\int (4R)^\Delta d\mu$ for each fixed $R<1$. The central mass alone
does not give this last estimate.

For the converse, take the vector of integrable actions divided by
$W$ and apply finite-dimensional positive cubature
\cite{BT} to $\omega$. The barycentre of an integrable vector lies
in the convex hull of its essential range of actual values. Indeed
a supporting hyperplane at a relative boundary point forces the
vector into that hyperplane almost surely, reducing dimension.
A relative interior point already lies in the convex hull.
Carath\'eodory's theorem finishes the argument. Any desired finite
set of atoms may be set aside and left unchanged in the cubature.
\end{proof}

The weak convergence here tests bounded continuous functions against
$\omega$, including the constant. Vague convergence on the original
open label space could lose both the pole and the tail. Even weak
convergence of $\omega$ by itself would be insufficient for the
unbounded jets. Equations \eqref{2.8} and \eqref{2.9}
supply the extra moment control.

\subsection{A constructive cutoff of finite witnesses}

One can recover convergent correlators even when the original finite
witnesses diverge off the symmetric point. The following estimate uses
whole primary blocks. It is useful when one wants the positive
spectral interpretation at each stage.

\begin{proposition}\label{4}
Let the first $N$ degrees of crossing hold exactly and $M\leq M_0$.
Fix $1/2<\zeta<1$, put $r=2\zeta-1$, and retain only primaries with
$\Delta\leq T$. Denote the resulting functions by $G_T,H_T$, keeping
the identity. If
\begin{equation}\label{2.12}
 N-1\geq\frac{32d}{1-\zeta},\qquad
 T\leq(1-\zeta)(N-1)/8 ,
\end{equation}
then
\begin{equation}\label{2.13}
 G_T(\zeta,\zeta)\leq
 D_\zeta:=\frac{2M_0(1+r)^q}{1-\zeta}
 \left((1-r)^{-q}+4\sum_{n\ {\rm odd}} B_n r^n\right).
\end{equation}
For $0<r'<r$, in $|2z-1|,|2w-1|\leq r'$ the crossing difference
$H_T(s,t)-H_T(-s,-t)$ has absolute value at most
\begin{equation}\label{2.14}
 \frac{2 (K+1)(T+q+K)^K n!\, B_n M_0}
           {K!(T-q-n+1)^n}
 +2D_\zeta(1-r)^{-q}\sum_{i>K}(i+1)(r'/r)^i ,
\end{equation}
for integers $0\leq K<n\leq N$, $n$ odd and $T>q+n-1$.
For $T\to\infty$ both terms decay exponentially in $T$ if
$K=\lfloor T/128\rfloor$ and $n$ is the largest odd integer
$\leq T/3$. A single choice such as $T=\sqrt N$ gives normal
subsequential convergence on the whole interior radial domain.
\end{proposition}

\begin{proof}
Apply \eqref{2.10} only to $E\leq N$. Odd terms through $N$
use \eqref{2.8}, and later terms obey
$|\binom{E-q}{n}|\leq B_n$ on this set. This bounds the ordinary
partial sum at $\zeta$ by the right side of \eqref{2.13} without
the factor $2/(1-\zeta)$. To restore all descendants of a retained
primary, let $E$ be the last level energy at most $N$, or any larger
level energy. With $U=E^2+j^2$, the outgoing sum in
\eqref{2.5} has numerator at most $U+dE$. Each allowed
denominator is at least $U-2d(E+1)-2\Delta^2$, by expanding the
Casimirs and using $j\leq E$, $\ell\leq\Delta$.
By \eqref{2.12} the sum of ratios times $\zeta$ is at most
$(1+\zeta)/2$. Summing the geometric tail proves \eqref{2.13}.

Put $x=2z-1$, $y=2w-1$. At energy $E$ the sum of absolute Taylor
coefficients of total degree $i$ of \eqref{2.7} in $x,y$ is at
most $(E+q)_i/i!$ by the binomial product formula. On $E>T$ the
sum through degree $K$ is at most $(K+1)(E+q+K)^K/K!$.
The ratio of this bound to $(E-q-n+1)^n/n!$ decreases in $E$.
Apply the positive-part estimate in lemma~\ref{2} to the
discarded primaries. Their odd jets exactly cancel the retained
ones. All higher coefficients of the retained function are bounded
by Cauchy's estimate on the bidisc of radius $r$, using
\eqref{2.13}. This proves \eqref{2.14}.
The exponential assertion follows for example from $n!\leq n^n$,
$K!\geq (K/e)^K$ and polynomial growth of $B_n$. Finally use
\eqref{2.13} at successively larger fixed radii and radial
positivity. The discarded central masses tend to zero by
\eqref{2.9}, so the limiting primary measure is the one from
theorem~\ref{3}.
\end{proof}

\subsection{Identifiability and discreteness}

\begin{proposition}\label{5}
A full scalar correlator in this class determines its primary
measure, after folding. A collection of reduced correlators
determines its matrix entries under the corresponding absolute
diagonal convergence assumptions. If a converging family of atomic
primary measures has a uniform bound on the number of labels
below each finite energy, then the limiting measure is locally
finite and atomic in support.
\end{proposition}

\begin{proof}
Project the ordinary expansion on each normalized Gegenbauer
polynomial, dividing by its squared norm. The result is the
Laplace transform in $-\log|z|$ of a locally finite energy measure
at angular spin $j$. It is unique. Indeed multiply the measure by
$2^{-E}$ and push it to $x=2^{-E}\in[0,1]$. All moments of the
finite measure are known and polynomials are uniformly dense.
The same proof applies to entries of finite variation after
weighting. These energy measures contain the primary contribution
at spin $j$ with coefficient one, plus known kernels shifting
lower primary energies by positive integers. Remove the identity
and proceed up half-open unit energy intervals starting at $\nu$.
This triangular inversion proves identifiability also for
continuous spectra. Finally any excess of distinct support points
strictly below a finite cutoff gives disjoint open sets of positive
limit mass. Each must have positive mass eventually, a contradiction
after enlarging the cutoff slightly. Folding may merge labels.
\end{proof}

Thus discreteness needs extra input. A uniform bound on
$\operatorname{Tr}\exp(-\beta D)$ for even one $\beta>0$ in a
state-space realization implies the counting bound, including
multiplicities, by comparison with $\exp(-\beta T)$ below $T$.
No such trace can be reconstructed just from one squared OPE
coefficient at each visible label.

\section{Mass bounds and duality}\label{sec:3}

\subsection{The homogeneous problem}

Let $y=-J(1)$. A finite functional is a real linear combination of
the coordinates of $J$. We write $\alpha J(g)$ for its action.
In this section $S$ obeys \eqref{2.4}. The first issue is to
get a bound on $M$ without assuming one.

\begin{theorem}\label{6}
The following two conditions are equivalent.
\begin{enumerate}
\item There is no nonzero positive full solution on $S$ with $c=0$.
\item Some finite functional satisfies
$\alpha J(g_\lambda)\geq W(\lambda)$ on $S$.
\end{enumerate}
When they hold, exactly one of the following is true. There is a
normalized full solution, or there is a finite functional $\beta$
with $\beta J(g_\lambda)\geq0$ on $S$ and $\beta y<0$.
In particular feasibility to every finite order, even with residuals
tending to zero in each fixed coordinate, is sufficient for a full
solution. The set of full solutions is compact in the sense of
theorem~\ref{3}, retaining the two endpoint copies if present.
\end{theorem}

\begin{proof}
Consider the convex hull of $J(\widehat g_\lambda)$ in the countable
product of real lines, with the product topology. If its closure
contains zero, take finite probabilities whose first $i$ coordinates
have absolute values below $1/i$. Apply theorem~\ref{3}
with $c=0$, $M_i=1$. The resulting homogeneous solution is nonzero.
Suppose instead that zero lies outside the closure. A basic
open neighbourhood of zero missing the convex hull restricts only
finitely many coordinates. Project onto these coordinates and call
the closure of the projected hull $C$. Then $0\notin C$. Let $v$
minimize the Euclidean norm on $C$. For $x\in C$, differentiate
$\|v+t(x-v)\|^2$ at $t=0$ from the right. We obtain
$\langle v,x\rangle\geq\|v\|^2>0$. The functional with coefficients
$v/\|v\|^2$ on these coordinates therefore takes values at least
one on every normalized jet. Multiplication by $W(\lambda)$ gives
the required inequality for $\alpha$. Conversely, integrating this
inequality against a homogeneous solution gives
$0\geq\int W\,d\mu$. Strict positivity of $W$ forces $\mu=0$.

Under the second condition any positive measure whose first
coordinates are close to $y$ has bounded central mass, since
\begin{equation}\label{3.1}
 M-1\leq\alpha y+\alpha J(G)\qquad(c=1).
\end{equation}
If $y$ belongs to the closure of the conical hull of $J(g_\lambda)$,
finite positive sums approximate it and theorem~\ref{3}
applies. Otherwise take a finite projection separating $y$ from the
cone as above. Denote the projected target by $y_0$ and the
nearest point in the closed projected cone by $z$. For every $x$
in the cone one has $\langle z-y_0,x-z\rangle\geq0$. Taking
$x=0$ and $x=2z$ gives $\langle z-y_0,z\rangle=0$. Thus the
functional with coefficients $z-y_0$ is nonnegative on the cone
and takes the value $-\|z-y_0\|^2<0$ at $y_0$. This is $\beta$.
The same bound and theorem give compactness, using metrizability of
weak convergence with countably many moment conditions.
\end{proof}

If normalized solutions exist and the first condition fails, adding
arbitrary multiples of a homogeneous solution gives unbounded mass.
Conversely an unbounded sequence of approximate solutions has a
subsequence whose division by $M_i\to\infty$ gives a mass-one
homogeneous solution. The alternative concerns uniform control.
It does not assert that every allowed support with a homogeneous
solution fails to have a normalized solution.

For example suppose $\Delta\geq g>\sqrt2\,a$ for all primaries.
Along the diagonal $\partial_s\log \rho((1+s)/2)|_0=\sqrt2$.
Hence $\partial_s H$ gives
\begin{equation}\label{3.2}
 M-1\leq\frac{q}{\sqrt2\,g-q}
\end{equation}
already at the first exact test. At equality $g=\sqrt2\,a$ a
positive lower bound for the action divided by $W$ still holds.
It is immediate at large $\Delta$, and on a compact label set the
action is strictly positive because there are positive descendants
of higher energy. For instance the extreme plane component of
\eqref{4.3} below has a positive second radial coefficient by
\eqref{4.5}. The folded endpoint, if present, has higher
energy as well. Continuity gives the bound. The same proof works
on the line with blocks $k_{2\Delta}$ and $\Delta>0$, dropping $t$
and the spin label. A fixed additional positive source with a
convergent OPE may be included in $G$ and moved to the right side
in the linear tests. Its first action is a fixed number and its
central mass is added to $M$. This gives finite-derivative convergence
in the gapped setting of \cite{HL}. The proof using the first derivative did require the stated lower bound on $\Delta$. The compactness theorem itself only uses the bound on $M$ and the endpoint condition.

\subsection{Optima and spectra}

Let $f$ be a primary observable such that $h=f/W$ is nonnegative,
upper semicontinuous on $\widehat S$ and bounded by a polynomial
in $\Delta$. Its endpoint value is taken after folding. For example
$\int f\,d\mu$ can be the weight of an individual specified atom,
counting all contributions at the label. Let $p_N$ be its supremum
at order $N$ and $p$ its supremum for full solutions.

\begin{theorem}\label{7}
Suppose the conditions of theorem~\ref{6} hold and
there is a normalized full solution. Then $p$ is finite, is attained,
and
\begin{equation}\label{3.3}
 \lim_{N\to\infty}p_N=p=
 \inf_{\alpha\ {\rm finite}}
 \left\{\alpha y:\ \alpha J(g_\lambda)\geq f(\lambda)
                       \ \text{for all }\lambda\in S\right\}.
\end{equation}
\end{theorem}

\begin{proof}
A high enough odd test bounds the polynomial moment uniformly by
\eqref{2.9} and \eqref{3.1}. The upper bound in the
Portmanteau theorem, first on compact sets with continuous cutoffs
and then using uniform integrability, gives upper semicontinuity of
the integral in the limit. Apply this to a sequence approaching
the decreasing limit of $p_N$. This proves attainment and the
first equality. The same values are obtained with finite spectra
in each finite problem by cubature once the observable is integrable.

Now take the cone of pairs $(J(\int g\,d\mu),b)$ for finite positive
sums and $b\leq\int f\,d\mu$. For $\epsilon>0$ its closure misses
$(y,p+\epsilon)$, by precisely the same compactness and upper
semicontinuity argument. A separating inequality has the form
$\alpha x-\eta b\geq0$ on the cone, with a strictly negative value
at this point. Here $\eta\geq0$ by downward closure, and $\eta=0$
is impossible by primal feasibility and cubature. Divide by $\eta$
to obtain a finite majorant with objective below $p+\epsilon$.
Every majorant integrates to an upper bound. This proves
\eqref{3.3}.
\end{proof}

Closed lower gap constraints can be optimized as well. Start from
a feasible class with a common mass bound. Suppose the allowed
sets for increasing gap $g$ are nested, are closed on the enlarged
space, and the intersection for $g_i\uparrow g$ is the allowed set
at $g$, including the endpoint rule. Approximate the decreasing
limit of the finite gap suprema by feasible witnesses. For every
strictly smaller threshold the weak limit is supported on the
corresponding closed set, hence also on the intersection. Thus a
finite limiting optimum is attained, and equals the full one. An
infinite threshold is interpreted by intersection over all finite
thresholds. This applies for example to lower scalar gaps bounded
away from $\nu$, with the other labels fixed.

The zero set argument requires more than equality of values. A
possibly infinite functional $\alpha_*$ may be used if its action
on crossing commutes with the spectral integral
\cite{Swapping,MP1,MP2}. One sufficient condition is convergence
of finite actions on the target and pointwise on the blocks, with
a common integrable majorant for the relevant solutions. If the
majorization and the optimal value are attained, then
\begin{equation}\label{3.4}
 \int_S (\alpha_* J(g_\lambda)-f(\lambda))\,d\mu=0 .
\end{equation}
Hence an optimizer is carried by the zero set. For an analytic
slack on each spin interval, nonzero as a function on every
component, the zeros are isolated. Local finiteness also needs
control at the endpoints, for example analytic continuation of
the normalized slack through them, with finitely many intervals
per compact set. Unitarity bounds the number of spins there.
A nonnegative slack bounded below by $\delta W$ off a neighborhood
of the zeros bounds the central mass there by the objective deficit
divided by $\delta$. For a matrix inequality the corresponding
statement puts the range of the density in the kernel of the
slack matrix, since positive matrices of zero trace pairing have
orthogonal ranges.

On a locally finite zero set with weights $p_i$, uniqueness for a
given optimizer is equivalent to absence of a nonzero signed sequence
$b_i$ with $p_i+b_i\geq0$, $\sum b_i J(g_i)=0$ and
$\sum |b_i|W_R(i)<\infty$ for every $R<1$. Here the functional must
swap on every such competitor. Indeed the perturbed weights have
normal convergence and all crossing jets, and saturation makes them
optimal. An alternative useful sufficient test is density of the
span of the normalized actions $J(g_i)/W_R(i)$ in the continuous
functions vanishing at infinity on this discrete set, for one
$R>r_*$. A signed difference times $W_R$ would annihilate that
space. None of these criteria determines invisible multiplicities.
Section~\ref{sec:5} gives a case of unique primary weights
with no attaining finite functional.

\section{Rigidity under a tail restriction}\label{sec:4}

Let $a\geq\nu=(d-2)/2$ and let
\begin{equation}\label{4.1}
 G_{\rm W}(z,w)=1+(zw)^a+
 \left(\frac{zw}{(1-z)(1-w)}\right)^a .
\end{equation}
Here and below $w$ denotes the independent second cross-ratio, often written
$\bar z$. The subscript refers to Wick contraction. We use the standard
unitary generalized free scalar representation, including its free limit
\cite{DolanOsborn,Heemskerk,HV,Moriwaki}. Its nonidentity spectrum has twists
$2a+2n$ and even spins. At $a>\nu$ all these coefficients are strictly
positive. At $a=\nu$ only $n=0$ remains.

\begin{theorem}\label{8}
Let $d\geq3$ be an integer. Suppose a normalized positive scalar four-point
solution has, for some finite $L$, no spectral mass on
\begin{equation}\label{4.2}
 \ell>L,\qquad \tau=\Delta-\ell<2a .
\end{equation}
Then $G=G_{\rm W}$ and its positive primary measure is the Wick measure.
In particular any different solution has positive mass below $2a$ at
arbitrarily large spins.
\end{theorem}

The threshold $2a$ and the proposed extremality of mean field theory
are familiar from the lightcone and dispersive bootstrap
\cite{FKPS,KZ,CH,PSZ,CHMRS,PQR,vR}. We give a contour argument for
measures. It does not assume a Regge trajectory or a meromorphic
inversion coefficient. The freedom to discard any bounded set of spins
will be useful. We first explain the subtraction that makes this possible.

\subsection{A subtraction with vanishing real discontinuity}

Put $Z(s)=4s/(1+s)^2$. For $0<b<1/4$ take the two radial variables
to be $s$ and $b/s$. Write $x=Z(s)$ and $y=Z(b/s)$. A subscript
$\mathrm I$ on the real axis $s>1$ means evaluation at the principal
radii $1/s,b/s$. A subscript $+$ means continuation from $0<s<1$
above $s=1$. These two evaluations have the same cross-ratios.

The restriction of one unitary block to a plane gives a positive sum
of products
\begin{equation}\label{4.3}
 k_{2h}(x) k_{2\bar h}(y),\qquad
 k_{2h}(x)=x^h\,{}_2F_1(h,h;2h;x),\qquad
 h+\bar h=\Delta+n,\quad |h-\bar h|\leq\ell .
\end{equation}
The bar on $\bar h$ is a label. In these products $h,\bar h\geq\nu/2$
and $h-\bar h$ is even. We recall why the branching properties
\cite{Hogervorst,PQR} suffice without any closed branching formula.
In the positive-energy module, remove null vectors and at each level take
the orthogonal complement of the two in-plane translations of the
preceding level. By adjointness this is the space of plane primaries.
Modulo these translation images the level is spanned by transverse
translations acting on the original primary. Those translations have
zero plane spin, proving the spin bound. Orthogonal decomposition into
the two commuting global conformal algebras gives squares of plane
three-point coefficients. The two translation strings have descendant
coefficients $(h)_k^2/(k!(2h)_k)$ and their barred counterparts,
by the $SL(2)$ raising and lowering relations. This gives
\eqref{4.3} level by level. Bose symmetry selects even plane
spins. Equivalently, radial positivity and the even angular expansion
forbid any odd plane spin. The ordinary positive series also gives
$h,\bar h\in\tau/2+\mathbb Z_{\geq0}$, by comparison of leading
powers. The diagonal sum converges by positivity at every radius below
one. These arguments apply separately to each exchanged representation.
All the integrals below may equivalently be read as integrals against
the resulting positive plane measure. The coefficients are Borel
functions, for example by the triangular subtraction of lower plane
levels.

\begin{lemma}\label{9}
Let $B$ be the integral of blocks over any part of the spectrum with
$\ell\leq L$. In the upper half $s$-plane, $|s|>b$, its continuation
satisfies
\begin{equation}\label{4.4}
 B_{\mathrm I}(s)=\operatorname{Re} B_+(s)\quad(s>1),
 \qquad B(s)=O_b(|s|^L)\quad (|s|\to\infty).
\end{equation}
For fixed $b$ the singularity at $s=1$ from above is at most
logarithmic. The same bound holds at $-1$.
\end{lemma}

\begin{proof}
The quadratic transformation and the Euler integral give
\begin{align}
 k_{2h}(Z(s))&=(4s)^h f_h(s^2),\nonumber\\
 f_h(u)&=\frac{\Gamma(h+1/2)}{\sqrt\pi\,\Gamma(h)}
 \int_0^1\frac{v^{h-1}\,dv}{\sqrt{1-v}\sqrt{1-uv}} .
 \label{4.5}
\end{align}
Use principal square roots and the product branch
$s^h(b/s)^{\bar h}=b^{\bar h}s^{h-\bar h}$. For real $s>1$ only the
portion $v<1/s^2$ contributes to the real part. Substitution of
$v=t/s^2$ gives $\operatorname{Re} f_h(s^2+i0)=s^{-2h}f_h(s^{-2})$.
This proves the first equality in \eqref{4.4} termwise.

Here are the estimates justifying continuation and integration.
The gamma ratio is bounded by $C_\nu(1+h)^{1/2}$. Replacing
$v^{h-1}$ by $v^{\nu/2-1}$ and $|1-s^2v|$ by
$|1-|s|^2v|$ gives a bounded integral for $|s|\geq 2$.
Indeed one splits at $2/|s|^2$ and scales the first piece by
$|s|^2$. Near $|s|=1$ the possible growth is
$O_\nu(1+|\log |1-|s|^2||)$ by integration at $v=1$.
For a bound also on the unit semicircle, set $t=1-v$ and
$\delta=|1-1/s^2|$. The last half of the integral is bounded by
a constant times $\int_0^{1/2}(t|t-\delta|)^{-1/2}dt$,
which is $O(1+|\log\delta|)$ for small $\delta$.
On compact sets away from $s=\pm1$ the moving square-root
singularity is locally integrable uniformly up to either bank.
The second Euler factor stays bounded on $|s|\geq1/2$.
With $D=h+\bar h$, the remaining factors are bounded there by
\[
 C_{b,L}\,(1+D)^{1/2}(4\sqrt b)^D\max(1,|s|^L).
\]
This is summable against the plane coefficients by diagonal convergence
at any radius between $\sqrt b$ and one. The original radial expansion
handles $b<|s|<1$. Dominated convergence now proves the lemma.
\end{proof}

\subsection{The contour and the logarithm}

Let $F=G-G_{\rm W}$ and let $B$ contain precisely the terms of $G$
with $\tau<2a$. The identity is excluded from $B$. By hypothesis $B$
has bounded spin. Set $U=F-B$. Both sums making up $U$ have radial
powers at least $a$ in each variable. In particular
\begin{equation}\label{4.6}
 \sup_{|s|=1/2}|U(s)|\leq C b^a .
\end{equation}
Here $b$ may be restricted to $0<b<1/8$. In estimates on the principal
real axis define $t_s=\min(s,1/s)$. Positivity and comparison of the
second radial variable with $1/2$ give, for $s\geq1/2$, $s\ne1$,
\begin{equation}\label{4.7}
 |U_{\mathrm I}(s)|\leq C(b/s)^a(1-t_s)^{-2a}.
\end{equation}
Indeed the majorizing sums at $t_s,1/2$ are bounded by the two
full correlators there. Crossing in the first variable together with
the reflection of the second sends $Z(t_s)$ to
$(1-t_s)^2/(1+t_s)^2$ and the other cross-ratio to a fixed interior
point. The remaining correlators are bounded by radial positivity.
For $s<1$ the symbol $\mathrm I$ just denotes the ordinary value.

For clarity, continuation of the \emph{full} correlator to the upper
half-plane follows directly from crossed-channel convergence. The
crossed radii are
\begin{equation}\label{4.8}
 T(s)=\left(\frac{1-\sqrt s}{1+\sqrt s}\right)^2,\qquad T(b/s).
\end{equation}
Both have modulus less than one and are nonzero in the open upper
half-plane. Choose logarithms by continuation from $b<s<1$.
With the prefactor $(xy/[(1-x)(1-y)])^a$ this defines the desired
holomorphic function by crossing. In the inner annulus its radial
expansion has only even integer powers of $s$, with real coefficients.
Hence $U(-\overline s)=\overline{U(s)}$ throughout the upper exterior
domain by reflection and uniqueness. For $\operatorname{Re}s\geq0$
and large $|s|$, both $1-|T(s)|$ and $1-|T(b/s)|$ are bounded below
by $c_b|s|^{-1/2}$. Radial domination and real crossing bound the
crossed sum by $O_b(|s|^{2a})$, while the prefactor is
$O_b(|s|^{-2a})$. Thus $F=O_b(1)$ at infinity on the whole semicircle.
Near $s=1$ the crossed sum is bounded for fixed $b$, so
$F=O_b(|1-s|^{-2a})$ suffices. Reflection handles $-1$.

Choose integers $m>a$ and $k$ with $2k>4m+L+1$, increasing $L$ to
zero if necessary. The even kernel
\begin{equation}\label{4.9}
 K(s)=\frac{(s^2-1)^{2m}}{s^{2k}}
\end{equation}
is positive on $s>1$. Integrate $K U$ over the upper half-annulus
with inner radius $1/2$, indenting at $\pm1$. Lemma~\ref{9}
and the bounds just proved remove the large arc and the indentations
for each fixed $b$. The two straight pieces add to twice a real part.
Equation~\eqref{4.6} therefore gives
\[
 \left|\int_{1/2}^\infty K(s)\operatorname{Re} U_+(s)\,ds\right|
 \leq C b^a .
\]
On the other hand \eqref{4.7} gives the same estimate for the
integral of $K|U_{\mathrm I}|$. The two branches agree on $(1/2,1)$.
By \eqref{4.4} the subtraction $B$ drops out of their real
difference. We have proved
\begin{equation}\label{4.10}
  \left|\int_1^\infty K(s)
 \big(F_{\mathrm I}(s)-\operatorname{Re} F_+(s)\big)\,ds\right|
 \leq C b^a .
\end{equation}
The constant here is independent of $b$. No estimate uniform in $b$
was needed on the arc at infinity.

For $s>1$ the factor $1-x$ winds once about zero, whereas $1-y$
does not wind. The crossed identity cancels in $F$. All the
nonidentity Wick terms have trivial monodromy after the crossing
prefactor is included. The real difference is consequently
\begin{equation}\label{4.11}
 F_{\mathrm I}-\operatorname{Re} F_+
 =2\left(\frac{xy}{(1-x)(1-y)}\right)^a
 \int \sin^2\!\big(\pi(\tau/2-a)\big)
       g_\lambda(1-x,1-y)\,d\mu(\lambda).
\end{equation}
Every term is nonnegative. The winding can also be read from
$T(s)$ in \eqref{4.8}, whose zero at one has order two.
This is the double discontinuity mechanism of \cite{CH,CHMRS}.

At each fixed $2<s<3$ the prefactor divided by $b^a$ has a strictly
positive limit. Every nonidentity block on the right grows at least as
$c_{\lambda,s}\log(1/b)$ for some $c_{\lambda,s}>0$.
Indeed one nonzero term in \eqref{4.3} suffices, since
$k_{2h}(1-y)/\log(1/y)\to\Gamma(2h)/\Gamma(h)^2>0$ for $h>0$.
Divide \eqref{4.10} by $b^a\log(1/b)$ and apply Fatou's lemma
on $(2,3)$ times the primary space. We conclude that
\begin{equation}\label{4.12}
 \tau/2-a\in\mathbb Z\qquad \mu\text{-almost everywhere}.
\end{equation}

\subsection{Removing poles and fixing the weights}

We finish the proof of theorem~\ref{8}. Put
$R=(zw)^{-a}(G-G_{\rm W})$. In view of \eqref{4.12}, the
powers of $z,w$ in this difference are integers bounded below by
$-M$ for some fixed integer $M\geq0$. The radial series with its
prefactor removed has the same property. It follows by normal
convergence that at fixed $0<w<1$, $R$ is holomorphic off $[1,\infty)$
apart from a possible pole of order at most $M$ at zero. Crossing
$R(z,w)=R(1-z,1-w)$ fills the cut apart from a possible pole at one.
In the half-plane $\operatorname{Re}z\leq1/2$,
$1-|\rho(z)|\gtrsim |z|^{-1/2}$ for large $|z|$, directly from the
square root formula. Radial domination followed by real crossing
then gives $|G(z,w)|=O_w(|z|^a)$, also for the Wick solution.
The other half-plane follows by crossing. Thus $R$ is bounded at
infinity. It belongs in each variable to the finite-dimensional span
of $1,z^{-j},(1-z)^{-j}$, $1\leq j\leq M$. Evaluating at a basis
of real interpolation points in one variable shows that the
coefficients in the other variable are rational as well.

If a negative shift occurs, choose the most negative one, $-p$.
Only finitely many spins contribute to it by \eqref{4.2}.
The coefficient of $z^{-p}$ is a nonempty positive finite combination
of $w^{-a}k_{\Delta+\ell}(w)$ at $\Delta-\ell=2a-2p$.
For instance in \eqref{4.3}, the minimum first exponent requires
$n=0$ and the extreme plane spin, whose coefficient is positive by
the leading Gegenbauer polynomial. These functions have a logarithm
with the same sign at $w=1$. This contradicts rationality.
There are no negative shifts. Consequently $R$ is constant, and the
exchange of the first two identical fields sends $(u,v)$ to
$(u/v,1/v)$. A constant times $u^a$ in $G-G_{\rm W}$ respects that
symmetry only if the constant vanishes. Finally the dimensions on
the remaining lattice are locally finite. Comparing successive lowest
powers in the ordinary radial expansion and using the linear
independence of the leading Gegenbauer polynomials gives equality of
the primary weights. This proves the theorem. \hfill$\square$

We use this conclusion only under a restriction on the entire
tail of spins. This hypothesis quantifies over every spin above $L$ and cannot be replaced in this proof by a condition at a single spin.

\section{Finite feasibility without a full solution}\label{sec:5}

For orientation, a probability on the positive integers can obey
$\mu\{j\}=0$ for $1\leq j\leq N$ by putting all its mass at $N+1$.
There is no probability obeying every constraint. The scalar block
problem has a different structure. With a mass bound the estimate
\eqref{2.9} forbids this type of escape of central mass.
We now exhibit failures using actual four-dimensional blocks.

\subsection{Interior points of finite moment cones}

In four dimensions the Wick labels are
$\Delta=2a+2n+\ell$, $n\geq0$, $\ell$ even. In our convention their
weights for $a>1$ are \cite{Heemskerk,HV}
\begin{equation}\label{5.1}
 p_{n,\ell}=
 \frac{2(\ell+1)(a-1)_n^2(a)_{\ell+n}^2}
 {\ell!\,n!\,(2+\ell)_n(2a+n-3)_n
   (2a+2n+\ell-1)_\ell(2a+n+\ell-2)_n}.
\end{equation}
The factor $\ell+1$ converts a unit leading lightcone coefficient
to a unit diagonal one. In particular $p_{0,0}=2$.

\begin{lemma}\label{10}
For every finite degree $N$ and every lower cutoff on $n,\ell$,
the Wick blocks above both cutoffs span all symmetric Taylor jets
through $N$ at $*$. Consequently there is a positive finite
spectrum matching the Wick jet, containing any prescribed finite
subset of its atoms with their exact weights, and allowing small
arbitrary symmetric jet corrections by changes of other strictly
positive weights.
\end{lemma}

\begin{proof}
Use the four-dimensional formula \cite{DolanOsborn,DO2}
\begin{equation}\label{5.2}
 g_{\Delta,\ell}=\frac{zw}{(\ell+1)(z-w)}
 \left(k_{\Delta+\ell}(z)k_{\Delta-\ell-2}(w)
       -k_{\Delta+\ell}(w)k_{\Delta-\ell-2}(z)\right).
\end{equation}
Multiplication by $(z-w)/(zw)$ is an isomorphism from symmetric
jets through $N$ to antisymmetric jets through $N+1$.
For fixed $i$, as $\beta\to+\infty$,
\begin{equation}\label{5.3}
 \frac{k_\beta^{(i)}(1/2)}{k_\beta(1/2)}
       =(\sqrt2\,\beta)^i+O_i(\beta^{i-1}) .
\end{equation}
Indeed in \eqref{4.5} the factor $f_{\beta/2}$ has uniformly
bounded derivatives on compact subdiscs, by its coefficients, and
is at least one at $r_*^2$. The leading power comes from
$(\log\rho)'(1/2)=2\sqrt2$.

If a nonzero functional annihilated all the determinants, extend it
antisymmetrically and let $P$ be its highest order symbol, a nonzero
homogeneous antisymmetric polynomial. Divide by the two positive
central factors and take $n,\ell$ to infinity along rays with
$\ell/n\to t>0$. By \eqref{5.3}, dividing by the highest
power of $n$ gives $P(2+2t,2)=0$ up to a nonzero common factor.
Homogeneity gives a contradiction. Select a finite basis avoiding
the prescribed atoms. Preserve it and those atoms and compress the
remaining Wick measure by cubature on the other labels.
Strict positivity on the basis and continuity of the inverse of
its jet matrix allow the stated corrections.
\end{proof}

\begin{theorem}\label{11}
Let $d=4$, $a=3/2$. Each of the following allowed sets admits finite
positive spectra with $c=1$ solving $J_N=0$ for every finite $N$.
Neither admits a full positive solution.
\begin{enumerate}
\item All even spins, including zero, with $\Delta-\ell>3$.
\item Scalars in $(1,5/4]\cup[5,\infty)$, and even spins
$\ell\geq2$ with $\Delta-\ell\geq3$.
\end{enumerate}
\end{theorem}

\begin{proof}
Use lemma~\ref{10}, reserving a basis with $n\geq1$ and
preserving $(3,0)$. In the first problem increase the dimensions
of all finitely many retained $n=0$ atoms by a common sufficiently
small positive number. In the second replace $(3,0)$ by
$(1+\epsilon,0)$ of the same central mass. Its ordinary weight is
$2W(3,0)/W(1+\epsilon,0)$. By lemma~\ref{1} the new jet tends
to the old one. In both cases correct by the reserved basis. All
weights remain positive, even with the entire jet of $G$ fixed.
In contrast theorem~\ref{8} forces every full solution to
have weight two at $(3,0)$.
\end{proof}

The first constraint is pointwise strict. It supplies no common
positive offset from three. With a fixed positive offset some
finite test must fail, by theorems~\ref{6}
and \ref{8}. Indeed a positive homogeneous solution with
the large-spin restriction could be added to $G_{\rm W}$,
contradicting rigidity. In the second example the support is
relatively closed in the long-label space. On adjoining the
normalized endpoint one must allow $(3,0)$, which violates the
original restriction. In fact every sequence solving successively
more tests in the second example has central mass tending to the
Wick mass, with mass $2W(3,0)$ converging to that endpoint. To see
this, apply the mass bound on the enlarged allowed set containing
$(3,0)$, then compactness and rigidity. The ordinary copy of $(3,0)$
is isolated from the original allowed set and receives no mass
before folding.

For the closed problem $\tau\geq3$ the maximum weight at $(3,0)$
is two. At every finite order it is strictly larger. Increase the
preserved weight slightly and compensate by the basis of
lemma~\ref{10}. By theorem~\ref{7} the finite bounds
converge, yet no finite derivative majorant attains the exact
value. This provides both a calibration of infinite-dimensional
duality and an obstruction to exact finite exposure.

\subsection{What can escape}

Even on the closed Wick support one cannot replace the cutoff in
proposition~\ref{4} by an assertion about the original
finite witnesses. Let $r_N\downarrow r_*$ from above. Choose a
Wick label with $n=0$ and arbitrarily large even $\ell$, and add
weight
\begin{equation}\label{5.4}
 \frac{\exp(-\sqrt{\Delta})}{W_{r_N}(\Delta,\ell)}.
\end{equation}
For fixed $N$ its entire jet through $N$ tends to zero as
$\ell\to\infty$. This follows by the Cauchy bound on a small
bidisc around $*$ whose radial moduli are below $r_N$. Use
lemma~\ref{10} to correct the jet and keep positivity.
Choose the label beyond the finite support used for the correction
and with $\Delta>N$. For any fixed $r>r_*$ the added term alone
contributes at least
$\exp(-\sqrt{\Delta})(r/r_N)^\Delta\to\infty$ at $Z(r)$.
The central mass is fixed and all fixed central moments converge
to those of the unique solution. What escapes is control in a
stronger exponential weight. The closed problem itself is feasible.

There is a different failure of discreteness. Take $a>2\nu$ and
vary $b$ in a nontrivial compact interval in $(\nu,a/2)$. The
product of independent unitary generalized free fields of dimensions
$b$ and $a-b$ has reduced correlator $G_{{\rm W},b}G_{{\rm W},a-b}$.
Every such product is a positive discrete solution. This follows
also by decomposing the tensor product of its two positive-energy
modules at successively higher energies. There are finitely many
levels and finite multiplicities below each fixed cutoff. A scalar
of dimension $2b$ occurs with weight two. Average with normalized
Lebesgue measure in $b$. Positivity and bounded diagonal values
justify the integral and the OPE, and the primary measure contains
a nonzero absolutely continuous scalar part. Finite Riemann sums
give full discrete solutions converging to this example. The
nonidentity twist is bounded below by $2\min(b,a-b)>2\nu$
uniformly, so there is no stress exchange. No stress or discrete
spectrum was required of the limit. The uniform lower bound on
twist follows by adding energies and bounding the spin of a tensor
product by the sum of the spins, also for derivatives.

\subsection{A test of a proposed homogeneous solution}

It is important to check positivity in $d$ dimensions before using an
identity-free function as a recession direction. Consider the
candidate in \cite{PZ}, in the convention \eqref{2.1} for $G$,
\begin{equation}\label{5.5}
 G_C=u^{a/2}+(u/v)^{a/2}+u^a v^{-a/2}.
\end{equation}
This is the connected combination from a Wick square, up to an
overall positive normalization. It is crossing symmetric.

\begin{proposition}\label{12}
For integer $d\geq3$ and $a\geq d-2$, \eqref{5.5} admits no
positive unitary block measure with normal interior convergence.
\end{proposition}

\begin{proof}
Set the radial variables to $r e^{\pm i\theta}$,
$\eta=\cos\theta$, and average over $\eta$ with the normalized
weight $(1-\eta^2)^{(d-3)/2}$. For a positive solution this
average $A(r)$ is a positive sum or integral of $r^E$, since it
selects just the spin-zero radial states. Analytic continuation
from positive $r$ into the first quadrant therefore requires
$|A(iR)|\leq A(R)$ for $0<R<1$.

With $D_\pm=1+r^2\pm2r\eta$, the expression to be averaged is
\[
 (4r)^a(D_+^{-a}+D_-^{-a})+
                  (4r)^{2a}(D_+D_-)^{-a}.
\]
The factors have no zeros inside the disc, with branches from
$r=0$. At $r=R\uparrow1$ the only singularities are at opposite
endpoints. Writing $\delta=1-R$, comparison with
$\int_0^1 t^{(d-3)/2}(\delta^2+t)^{-a}dt$ gives
$A(R)=O(1+|\log\delta|+\delta^{d-1-2a})$.
At $r=iR$ the last term has a common phase and
$D_+D_-=(1-R^2)^2+4R^2\eta^2$. Integration over
$|\eta|\leq\delta$ alone gives magnitude at least
$c_0\delta^{1-2a}$ for its average. The first two terms have
absolute averages of order at most
$1+|\log\delta|+\delta^{1-a}$ by integration near zero.
Since $d>2$ and $a\geq1$, the last term dominates all these
bounds, contradicting the required inequality.
\end{proof}

This test concerns the isolated connected combination. The full
Wick square has additional contractions. The proposition by itself
makes no claim about other homogeneous solutions at the same
external dimension.

\subsection{A positive homogeneous family}

There do exist positive recession directions. In four dimensions
the positive structure $J_0$ of \cite{NRT}, after multiplication
by $u/v^3$, is exactly the $p=3$ instance below. We extend that
case to continuous powers and restrict to three dimensions.

\begin{theorem}\label{13}
In $d=3,4$, let $p\geq5/2$ and $a=p+1$. Then
\begin{equation}\label{5.6}
 G_{\rm h}=u+u/v+u^p+(u/v)^p+u^{p+1}/v+u^{p+1}/v^p
\end{equation}
is a nonzero positive full solution with $c=0$. In particular the
central mass is unbounded in the unrestricted normalized problem
for all $a\geq7/2$ in these dimensions.
\end{theorem}

\begin{proof}
This is $G_{{\rm W},1}G_{{\rm W},p}-G_{{\rm W},p+1}$, so it has
the required crossing. Subtraction calls for a proof of positivity.
Work first in four dimensions. The first two terms are the
nonidentity free scalar exchange. For the remaining terms start
with $u^p+u^{p+1}/v$. On multiplying by $(z-w)/(zw)$, this is
\begin{equation}\label{5.7}
 \Phi\wedge(\Psi-T),\qquad
 \Phi=z^p,\quad\Psi=z^{p-1},\quad T=\frac{z^p}{1-z},
\end{equation}
where $f\wedge g=f(z)g(w)-f(w)g(z)$. Adding the other two terms
symmetrizes the first pair, doubling even-spin coefficients and
removing odd spins.

Write $K_h=k_{2h}$. The coefficient of $K_{p+m}$ in $\Phi$ is
\begin{equation}\label{5.8}
 A_m(p)=\frac{(-1)^m(p)_m^2}{m!(2p+m-1)_m},\qquad m\geq0 .
\end{equation}
For example, apply $z^2((1-z)\partial_z^2-\partial_z)$ to $z^p$
and use its eigenvalue $h(h-1)$ on $K_h$. This gives
$A_m(p)=-p^2 A_{m-1}(p+1)/(m(2p+m-1))$ for $m\geq1$, proving
the formula by triangularity. The expansion of $\Psi$ starts with
$K_{p-1}$. At $K_{p+m}$ the coefficients of $\Psi$ and $T$,
respectively, divided by $A_m(p)$, are
\begin{align}
 -L_m&=-\frac{(p-1)^2}{(m+1)(2p+m-2)},\nonumber\\
 R_m&=\sum_{j=0}^m\frac{(-m)_j(2p+m-1)_j}{(p)_j^2}
   =(p-1)\int_0^1(1-x)^{p-2} P_m^{p-1,p-1}(x)\,dx . \label{5.9}
\end{align}
Here $P_m^{\alpha,\beta}(x)={}_2F_1(-m,m+\alpha+\beta+1;
\alpha+1;x)$ is the shifted Jacobi polynomial normalized at zero.
For $T$ expand the geometric series, apply \eqref{5.8} and
integrate each monomial using the beta integral. The symmetric
Jacobi polynomial has absolute value at most one by its Gegenbauer
Fourier series, so $|R_m|\leq1$.

We show that $R_m$ decreases. Subtract consecutive symmetric
polynomials using
\[
 P_m^{p-1,p-1}-P_{m+1}^{p-1,p-1}
   =\frac{2(m+p)}p\,x P_m^{p,p-1},
\]
which follows by comparing coefficients. Rodrigues' formula and
$m$ integrations by parts show that $R_m-R_{m+1}$ has the sign of
\begin{equation}\label{5.10}
 \int_0^1 x^{m+p}(1-x)^{m+p-1}(-1)^m
 \frac{d^m}{dx^m}\left(\frac{x^{1-p}}{1-x}\right)dx .
\end{equation}
Boundary terms vanish by the endpoint powers. For even $m$ the
derivative is positive. Indeed the function differentiated is a
positive integral of $\exp(-s x-t(1-x))$ with weight
$s^{p-2}ds\,dt/\Gamma(p-1)$ on the positive quadrant.
For odd $m$, Leibniz' rule and the beta integral reduce
\eqref{5.10}, up to a positive factor, to
\[
 \sum_{j=0}^m (-1)^j\,(j+1)!\,\frac{(p-1)_{m-j}^2}{(m-j)!}.
\]
Put $V_l=(p-1)_l^2/(l!(l+1)!)$. This sequence is increasing since
$V_{l+1}/V_l=(l+p-1)^2/((l+1)(l+2))>1$ for $p\geq5/2$.
Pairing $j$ and $m-j$ gives alternating terms of magnitudes
\[
 (j+1)!(m-j+1)!\,(V_{m-j}-V_j),
 \qquad 0\leq j\leq(m-1)/2.
\]
These are positive and decreasing, which proves the claim.

For even spin $\ell$ the coefficient of
$K_{p+n+\ell}\wedge K_{p+n-1}$ in \eqref{5.7} is positive.
For $n=0$ it equals $A_\ell(p)$. For $n\geq1$, setting
$i=n-1$, $m=n+\ell$, it is
\[
 A_m(p) A_i(p)\big(L_m+R_m-L_i-R_i\big)>0
\]
by opposite parity and strict decrease of $L_m+R_m$.
Equation \eqref{5.2} contributes only a positive normalization.
The exchanges have $\Delta=2p+2n+\ell$, above unitarity.
The series manipulations converge normally by \eqref{4.5},
$|R_m|\leq1$ and the bound $|A_m(p)|\leq C_p\,4^{-m}(1+m)^{C_p}$
from Stirling's formula. The apparent pole at $z=w$ is removable
by antisymmetry, with convergence there by Cauchy estimates.

Finally restrict to three dimensions. Restriction of each unitary
four-dimensional module to a hyperplane decomposes by the same
orthogonal-complement argument as in \eqref{4.3}. It gives
nonnegative squared projections onto three-dimensional primaries,
with no identity created. Diagonal positivity gives convergence of
the restricted sum. Adding arbitrary positive multiples to
$G_{{\rm W},a}$ proves the last assertion.
\end{proof}

\section{A closed discrete counterexample}\label{sec:6}

Failure of existence is possible even with no missing endpoints.

\begin{theorem}\label{14}
Let $d=3$ or $4$, $a=15/2$, and impose exactly the allowed set
\begin{equation}\label{6.1}
 \ell=0,2,4,\ldots,\qquad \Delta-\ell=6,8,10,\ldots .
\end{equation}
Every finite derivative problem with identity coefficient one
has a positive finite solution. There is no full positive
solution, even allowing arbitrary Borel measures. For any sequence
of witnesses with orders tending to infinity the central mass
tends to infinity. The latter conclusion still holds for residuals
tending to zero in each fixed coordinate.
\end{theorem}

The obstruction to a full solution is elementary. It is also a
special case of the lightcone requirement of twist near $2a$
\cite{FKPS,KZ,PQR,vR}. For $0<w<1$ consider the functions
$(1-w)^a G(z,w)$ of $z$. By \eqref{6.1} and \eqref{2.3}
these have nonnegative integer-power series in the unit disc.
For $0<z<1$ crossing gives, as $w\uparrow1$,
\begin{equation}\label{6.2}
 (1-w)^a G(z,w)
 =\left(\frac{zw}{1-z}\right)^a G(1-z,1-w)
 \longrightarrow \left(\frac{z}{1-z}\right)^{15/2}.
\end{equation}
The crossed nonidentity part vanishes by the gap in each power
and diagonal domination. The real bounds control absolute values
on compact subdiscs by positivity. A subsequential holomorphic
limit at zero cannot agree with the right hand side. Theorem
\ref{3} now excludes any bounded subsequence of the
central masses. It remains to show feasibility to every finite order.

\subsection{A homogeneous solution on the required lattice}

For $i,j\in\{0,2,4\}$, $i\ne j$, define
\begin{equation}\label{6.3}
 Q_{ij}=u^{i+j+1}v^{-i-1/2},\qquad
 Q=\sum_{i\ne j}Q_{ij}.
\end{equation}
The six terms are the permutations of three powers $1/2,5/2,9/2$
on the three pairings of four points. In particular $u^{-a}Q$
is symmetric in $u,v$, and $Q$ is invariant under the other
pair exchange. There is no constant term.

\begin{lemma}\label{15}
In four dimensions $Q$ has a normally convergent block expansion
with strictly positive weights at every label in \eqref{6.1}
and none elsewhere.
\end{lemma}

\begin{proof}
We give the details of the coefficient computation. Let $P_k$ be
the usual Legendre polynomial with $P_k(1)=1$ and
$C_k=\binom{2k}{k}$. For a power series $f$ vanishing at zero,
the coefficient of $k_{2(k+1)}$ is
\begin{equation}\label{6.4}
 \frac1{C_k}\operatorname*{Res}_{z=0}
    z^{-2}P_k(2/z-1) f(z)\,dz .
\end{equation}
Indeed the Casimir $z^2\partial_z(1-z)\partial_z$ is symmetric
for this residue pairing, and the polynomial in $2/z-1$ has
eigenvalue $k(k+1)$. Distinct eigenvalues are orthogonal.
Its leading term at zero fixes the normalization.

Use the Legendre variable $X'=2/z-1$ in the one-variable
calculation. Here $[X'^{-1}]_\infty$ denotes the
Laurent coefficient at large $X'$, with no residue sign. Define
\begin{equation}\label{6.5}
 M_{ij}(k)=[X'^{-1}]_\infty P_k(X')
   (X'-1)^{-i-1/2}(X'+1)^{-j-1/2}.
\end{equation}
In particular for $f=z^{i+j+1}(1-z)^{-i-1/2}$ the result of
\eqref{6.4} is $2^{i+j}M_{ij}(k)/C_k$.
Set $T_k=k(k+1)$ and
\[
 b_k=\begin{cases}
  \displaystyle\int_{-1}^1\frac{P_k(x)}{\pi\sqrt{1-x^2}}\,dx,
       &k\ \text{even},\\[4pt]
  \displaystyle\int_{-1}^1\frac{P'_k(x)}{\pi\sqrt{1-x^2}}\,dx,
       &k\ \text{odd}.
 \end{cases}
\]
Both values are strictly positive by the constant Fourier
coefficient of an even Gegenbauer polynomial, using $P'_k=C_{k-1}^{3/2}$
in the odd case. Both are polynomially bounded in $k$.

For $e=k\bmod2$, write $M_{ij}(k)=b_k F^e_{ij}(T_k)$. All
polynomials needed here are given by
\begin{align}
 F^0_{00}&=1,\quad F^1_{00}=0,\quad F^0_{10}=T,\quad F^1_{10}=1,
       \nonumber\\
 F^e_{ij}&=(-1)^{i+j+e}F^e_{ji}\quad(i<j),\nonumber\\
 F^e_{ij}&=(F^e_{i,j-1}-F^e_{i-1,j})/2\quad(i\geq j\geq1),
       \label{6.6}\\
 2(i-1/2)^2 F^e_{i0}
  &=(T-i(i-1)) F^e_{i-1,0}+\tfrac12 F^e_{i-1,1}
                \quad(i\geq2).\nonumber
\end{align}
To verify the first line, $[X'^{-1}]_\infty$ against
$(X'^2-1)^{-1/2}$ is the arcsine average, by its binomial
series. For odd $k$ only the numerator $X'$ in
$(X'+1)(X'^2-1)^{-3/2}$ contributes to $M_{10}$, and integration by
parts in the Laurent coefficient gives $b_k$. For even $k$,
use the Legendre operator $\partial_x((x^2-1)\partial_x)$.
On $f=(x-1)^{-q}(x+1)^{-r}$ it acts as multiplication by
\[
 (q+r)(q+r-1)+\frac{2q^2}{x-1}-\frac{2r^2}{x+1}.
\]
It is symmetric for the Laurent coefficient pairing, giving
$M_{10}=T_k b_k$ for even $k$ at $q=r=1/2$ and the last line
of \eqref{6.6} in general. The other lines are parity at
infinity and partial fractions.

For $\lambda$ in \eqref{6.1} put $n=(\Delta-\ell-4)/2\geq1$,
$m=n+\ell+1$, $e=m\bmod2$. Define
\begin{align}
 B_e(X,Y)=\sum_{(i,j)=(4,2),(4,0),(2,0)}4^{i+j}
 \big(& F^e_{ij}(X) F^{1-e}_{i-1,j}(Y)\nonumber\\
       &- F^e_{i-1,j}(X)F^{1-e}_{ij}(Y)\big).\label{6.7}
\end{align}
The block weight is
\begin{equation}\label{6.8}
 p_{m,n}=(\ell+1)\frac{b_m b_n}{C_m C_n}
                      B_e(T_m,T_n).
\end{equation}
Indeed multiplication by $(z-w)/(zw)$ inserts the difference
of the two Legendre variables divided by two, with the $w$
variable first. Multiplication by $X'$ in \eqref{6.5} gives
$M_{ij}+M_{i-1,j}$. Antisymmetrization cancels the first term.
Swapping $i,j$ doubles the coefficient for opposite parities of
$m,n$ and cancels it for equal parities. This proves
\eqref{6.8} by \eqref{5.2}. The minimum power in either
variable after multiplication is two, so no lower $n$ occurs.

Here is a short finite sign test. Put $n=1+e+2x$,
$m=n+1+2y$, and $D_e(x,y)=B_e(T_m,T_n)$.
For $i\geq j$ the degrees in \eqref{6.6} are at most
$i$ for even parity and $i-1$ for odd parity, with the zero
polynomial allowed. Hence $D_e$ has total degree at most twelve.
In the Newton basis $\binom{x}{r}\binom{y}{s}$ its coefficients
are
\begin{equation}\label{6.9}
 d^e_{rs}=\sum_{u=0}^r\sum_{v=0}^s
 (-1)^{r+s-u-v}\binom ru\binom sv D_e(u,v),
 \qquad r+s\leq12 .
\end{equation}
Rational evaluation of \eqref{6.6}--\eqref{6.9} gives
\[
 \begin{array}{c|r|rrr}
 e&d^e_{00}&\text{positive}&\text{zero}&\text{negative}\\\hline
 0&96&76&15&0\\
 1&352/3&65&26&0
 \end{array}
\]
Appendix~\ref{app:A} gives an independent check. Since
$x,y$ are nonnegative integers this proves strict positivity.
The binomial factors $C_m C_n$ grow as $4^{m+n}$ up to powers.
Equations \eqref{4.5} and \eqref{6.8} imply normal
convergence at every smaller radial modulus, also on the
removable diagonal. The formal expansion is thus the desired
analytic one.
\end{proof}

\subsection{Solving the finite tests}

The lattice in \eqref{6.1} is the Wick lattice for external
dimension three. Lemma~\ref{10} is a statement about the
blocks themselves, independent of the external dimension used
to form $J_N$. Multiplication by the analytic nonzero prefactor
at $*$ is invertible on symmetric jets. Thus for every $N$ one
can select finitely many labels and real coefficients $a_i$ such
that
\[
 J_N\left(1+\sum_i a_i g_i\right)=0 .
\]
Add $L Q$ with $L>0$ so large that $a_i+L p_i>0$ at each of the
selected labels. All other coefficients are positive by
lemma~\ref{15}. The added function solves homogeneous crossing
exactly. Cubature now gives a positive finite spectrum. In three
dimensions restrict these functions from four dimensions before
cubature. The restricted blocks have a positive decomposition as
in theorem~\ref{13}. Their ordinary powers in both variables
are integers at least three. Positivity of \eqref{2.3}
prevents any new primary with a noninteger or smaller leading
exponent, and Bose symmetry selects even spins. Thus the same
allowed set works in three dimensions. Together with
\eqref{6.2} this proves theorem~\ref{14}.
\hfill$\square$

The example separates cone membership from membership in the
closure of its finite projections. No finite derivative exclusion
is possible, although a full solution is ruled out by a
one-variable analytic limit. The mass divergence occurs on an
allowed set that is already closed and locally finite, far from
any shortening pole.

\subsection{Exponential cost of exact finite feasibility}

Write $m_N$ for the infimum of $M$ among normalized exact witnesses
through order $N$ on a specified support, with value $+\infty$ if
there are none. The next bounds concern the derivative order,
not the number of equations.

\begin{proposition}\label{16}
In any integer $d\geq3$, if $a$ is nonintegral and all allowed
twists are positive even integers, then for all large $N$
\begin{equation}\label{6.10}
 m_N\geq c_a N^{-3a-1} 2^{N/8}.
\end{equation}
In the examples of theorem~\ref{14}, in both dimensions,
\begin{equation}\label{6.11}
 2^{1/8}\leq\liminf_{N\to\infty}m_N^{1/N}
 \leq\limsup_{N\to\infty}m_N^{1/N}\leq r_*^{-2}=17+12\sqrt2 .
\end{equation}
\end{proposition}

\begin{proof}
The lower bound uses the ordinary positive expansion. Let $U$
be its polynomial through energy $N$, including the identity.
All other monomials have strictly positive integer powers in
both variables. The first step of the proof of
proposition~\ref{4}, before restoring descendants, gives
\[
 \sup_{|z|,|w|\leq1-1/(3N)}|U(z,w)|\leq C_a M N^q .
\]
Indeed $B_j=(q)_j/j!$ since $q=2a\geq1$, and the binomial
generating function bounds the sum in \eqref{2.13}.
No cutoff on primaries is used here.

Choose coordinates in which the two channels have interchanged
radii of analyticity. Put
\begin{equation}\label{6.12}
 L(x)=\frac{2(1+x)}{4+x},\quad
 A(x,y)=(1-L(x))^a L(y)^a U(L(x),1-L(y)),\quad
 a_{ij}=[x^iy^j]A .
\end{equation}
For $b=1-1/N$ the bidisc $|x|\leq2b$, $|y|\leq b$ maps into
the preceding domain. In fact the two moduli are at most
$2(1+2b)/(4+2b)$ and $(2+b)/(4-b)$, respectively, by
maximization on the circles. The prefactors have holomorphic
branches on the bidisc and bounded modulus. Thus
\[
 |a_{ij}|\leq C_a M N^q(2b)^{-i}b^{-j}.
\]
With the complete formal jets in place of $U$ the coefficients
would be symmetric through total order $N$, by crossing and
$z,w$ symmetry. We claim that for $n=\lfloor N/8\rfloor$,
\begin{equation}\label{6.13}
 \max_{0\leq i\leq n}|a_{in}-a_{ni}|
 \leq C_a M N^{q+1}\left(\frac{(4e)^{1/4}}{2}\right)^N .
\end{equation}
Here $e$ is Euler's number. To prove the claim let $h$ be the
largest odd integer at most $(N-\lceil q\rceil)/2$. On $E>N$,
\[
 \binom{E-q}{h}\geq (E/N)^h\binom{N-\lceil q\rceil}{h}
       \geq c_a(E/N)^h\,2^N/N .
\]
The first comparison is factor by factor, and the second uses
a central binomial coefficient or its neighbor. For each
omitted monomial, per unit central mass, apply Cauchy's estimate
on the bidisc of radius $\eta=N/(4E)$. Both $|2L(x)|$ and
$|2(1-L(y))|$ are at most $1+\eta$ there. Including the prefactor,
every coefficient through degree $2n$ is bounded by
$C_a e^{N/4}(4E/N)^{N/4}$. Since $h\geq N/4$ for large $N$,
the positive-part estimate of lemma~\ref{2} proves
\eqref{6.13}. The integration requires only finite moments.
In particular it does not presume convergence of the uncut
witness anywhere off center.

Now $A(-1,y)=L(y)^a$ exactly, by the powers in $U$. In the sum
$\sum_i(-1)^i a_{in}$ use the direct bound for $i>n$, and replace
$a_{in}$ by $a_{ni}$ for $i\leq n$. Both geometric sums are at
most $C_a M N^q\,2^{-n}b^{-2n}$. The factor $b^{-2n}$ stays
bounded, and the error summed over $i$ is absorbed since
$((4e)^{1/4}/2)^8=e^2/16<1/2$. We conclude that
\[
 |[y^n]L(y)^a|\leq C_a M N^q\,2^{-n}.
\]
On the other hand this coefficient is asymptotic to
$(-1)^n(2/3)^a n^{-a-1}/\Gamma(-a)$. Expand $(1+y)^a$
by the binomial formula and use the gamma ratio asymptotic.
Convolution with $(2/(4+y))^a$ multiplies the leading term by
its value at $-1$, since its coefficients decay exponentially.
For example one may split the convolution at $n/2$ and apply
dominated convergence to the first part. Nonintegrality makes
the constant nonzero. This proves \eqref{6.10}.

For the upper bound we give an explicit interpolation in radial
variables. The following argument works whenever the homogeneous
solution $Q$ in four dimensions has, for some fixed integer $T$,
the lower bound
\begin{equation}\label{6.14}
 p_{m,n}\geq c\,\frac{(\ell+1)4^{-m-n}}{\sqrt{(m+1)(n+1)}},
 \qquad n\geq\max(0,T-2),\quad \ell\ \text{even}
\end{equation}
on the permitted lattice, with $n=(\Delta-\ell-4)/2$ and
$m=n+\ell+1$ as before. This holds for \eqref{6.3} with
$T=3$. Indeed $B_e$ is bounded below by its strictly positive
constant in the Newton basis. With $C_j=\binom{2j}j$ one has
$C_j\asymp4^j/\sqrt{j+1}$, $b_{2j}\asymp1/(j+1)$ and
$b_{2j+1}\asymp j+1$ by the formulas in
appendix~\ref{app:A}.

Write $r=\rho(z)$, $s=\rho(w)$, $p=r_*^2$ and
$B(r)=(r^2-p)/(1-pr^2)$. Fix an integer $k$ with $2k\geq\max(2,T)$.
Let $P_N(X,Y)$ be the Taylor polynomial of total degree $N$
of
\[
 -\left(\frac{1+pX}{p+X}\frac{1+pY}{p+Y}\right)^k
\]
at zero. Then $V_N=(rs)^{2k}P_N(B(r),B(s))$ is symmetric and
even in each radius. Since $r^2=(p+B(r))/(1+pB(r))$,
$1+V_N$ vanishes through degree $N$ at the center. For any
$0<\sigma<p$ and $\epsilon>0$, on a sufficiently small fixed
enlargement of the closed unit bidisc,
\[
 |V_N|\leq C_{\sigma,\epsilon,k}(N+1)^2
             ((1+\epsilon)/\sigma)^N .
\]
Indeed $|B|\leq1$ in the unit disc and one uses Cauchy's estimate
at radius $\sigma$ in the two Taylor variables. The same bound
up to a constant holds for $(1/w-1/z)V_N$, since
$1/z=(r^{-1}+2+r)/4$ and the poles are canceled.
The latter function has only powers $r^i s^j$ with $i,j\geq2k-1$
and $i+j$ odd. The sum of the absolute coefficients weighted
by $\sqrt{ij}$ satisfies the same bound by Cauchy's estimate
on the enlarged bidisc.

For clarity, the coefficient of $k_{2(m+1)}$ in $r^i$, $i\geq1$,
has absolute value at most $C4^{-m}\sqrt{i/(m+1)}$.
By \eqref{6.4} it equals
\[
 4^{-m-1}[r^{m+1-i}](1-r^2)
       \sum_{j=0}^{m}\frac{C_j C_{m-j}}{C_m}\,r^{2j}.
\]
This follows by factoring the Legendre generating function at
$(r+r^{-1})/2$. Only $j\leq m/2$ can contribute and
$C_j C_{m-j}/C_m\leq C/\sqrt{j+1}$. For either contributing
index, $(j+1)i\geq c(m+1)$, giving the bound.
Consequently the determinant formula \eqref{5.2} expands $V_N$
with the spins and twists in \eqref{6.14} and with signed
weights bounded in absolute value by
$C_{\sigma,\epsilon,k}(N+1)^2((1+\epsilon)/\sigma)^N p_{m,n}$.
Indeed the expansion preserves parity, and the minimum power
requires $n+1\geq2k-1$. The coefficient bound also proves normal
convergence by comparison with $Q$, so the formal expansion
represents $V_N$.

Adding that multiple of $Q$ to $1+V_N$ gives a positive witness.
Its central mass comes entirely from the multiple of $Q$.
Cubature preserving $M$, and restriction before cubature in
three dimensions, give finite witnesses. Letting $\sigma\uparrow p$
and $\epsilon\downarrow0$ proves \eqref{6.11}.
\end{proof}

The two exponential bases need not be optimal. The lower bound
uses the nonanalytic power imposed by the identity, while the
interpolant in the upper bound cancels the entire finite jet
before the homogeneous contribution is added. Neither rate is claimed for arbitrary
coordinatewise errors tending to zero.

\subsection{A finite-dimensional restriction on homogeneous limits}

There is a useful explanation for the choice of external dimension.
The polynomial structure is related to rational conformal
correlators \cite{GCI,NRT}. We impose the lattice directly on a
four-point measure and allow nonintegral external dimension.
Let $T\geq1$ be an integer and restrict to twists in
$2T+2\mathbb Z_{\geq0}$, still imposing unitarity.

\begin{proposition}\label{17}
If a nonzero positive homogeneous solution exists on this lattice,
then $M'=2a-3T$ is a nonnegative integer and
\begin{equation}\label{6.15}
 G=u^T v^{T-a}\,\mathcal P(u,v,1)
\end{equation}
for a symmetric homogeneous polynomial of degree $M'$ in three
variables. In particular for \eqref{6.1} at $a=15/2$ all
normalized subsequential limits after division by the central mass
belong to a space of dimension at most seven.
\end{proposition}

\begin{proof}
With no identity present, both ordinary powers are integers at
least $T$. For fixed $0<w<1$, $P=u^{-T}v^{a-T}G$ is therefore
holomorphic at zero, and the radial expansion fills the plane
cut at $[1,\infty)$. Crossing for $P$ fills the other cut and
the point one. To estimate growth use
$\operatorname{Re}z\leq1/2$ as in the proof of
theorem~\ref{8}. At the majorizing first radius
$r=|\rho(z)|$ and fixed second radius, real crossing gives
$O((1-r)^{-2(a-T)})$ for $G$, since the first crossed power is
at least $T$. Here $1-r$ is comparable to $|z|^{-1/2}$ at
infinity in that half-plane. Thus $P=O_w(|z|^{2a-3T})$.
Crossing gives the same bound on the other half-plane.
Polynomial growth and interpolation in $w$ show that $P$ is a
symmetric polynomial in $z,w$ of individual degree at most
$\lfloor M'\rfloor$, or zero if $M'<0$.

Every such polynomial is a polynomial of total degree at most
$\lfloor M'\rfloor$ in $u,v$. Indeed pair the monomials as
$(zw)^j(z^k+w^k)$ with $j+k\leq\lfloor M'\rfloor$ and use
$z+w=1+u-v$. The two permutations say
$P(u,v)=P(v,u)=v^{M'}P(u/v,1/v)$, with the second equality
read as invariance of $P(u,v)$ under the weighted exchange.
For nonzero $P$ the powers require integral $M'$. Homogenizing
now gives the stated symmetry. At $M'=6$ there are seven
partitions of six into at most three parts. The assertion about
limits follows by theorem~\ref{3} after rescaling.
\end{proof}

The polynomial restriction leaves block positivity to be checked.
For example the polynomial in \eqref{6.3} is the orbit sum of
the monomial with exponents $4,2,0$. If $a$ is neither integral
nor half-integral, \eqref{6.2} with exponent $a$ rules out
a normalized solution on any such closed lattice, and
proposition~\ref{17} rules out a homogeneous one. In that
case a finite derivative exclusion necessarily exists.

\subsection{Prescribed low exchanges and a common Ward matrix}

There is a version in which removing the stress tensor cannot
account for the obstruction.

\begin{corollary}\label{18}
Take any finite number $k\geq1$ of orthonormal real external
scalars, all of dimension $15/2$ in $d=3$ or $4$. Allow a common
positive matrix measure on \eqref{6.1}, together with the
identity and a single isolated exchange at $(d,2)$. Fix their
pair vectors to be $\delta_{ij}$ and $t\delta_{ij}$ respectively,
for any prescribed $t>0$. Thus all external scalars have the same
stress Ward normalization. All finite mixed four-point derivative
tests have positive finite solutions. No full solution exists.
The infimum $m_N$ of the largest diagonal central mass among
these witnesses satisfies \eqref{6.11}.
\end{corollary}

\begin{proof}
The tensor
\[
 C_{ij,kl}=\delta_{ij}\delta_{kl}+
           \delta_{ik}\delta_{jl}+\delta_{il}\delta_{jk}
\]
is fully symmetric. On symmetric pair matrices $X$ it has
quadratic form $(\operatorname{tr}X)^2+2\operatorname{tr}(X^2)$.
Thus $C Q$ solves homogeneous mixed crossing and is positive
definite on symmetric pairs at each four-dimensional lattice
label. The antisymmetric channel is zero, as allowed here.

For each $N$, apply lemma~\ref{10} to match the entire
symmetric jet through $N$ of $-1-t^2g^{(d)}_{d,2}$ by a signed
finite sum $P_N$ of four-dimensional lattice blocks. This is a
statement about analytic functions of two variables and works
also for the three-dimensional target jet. Put
\[
 G_{ijkl}=\delta_{ij}\delta_{kl}
     \big(1+t^2g^{(d)}_{d,2}+P_N\big)+L C_{ij,kl}Q .
\]
The parenthesis vanishes through order $N$, including after
multiplication by any regular crossing prefactor and exchange
$z,w\mapsto1-z,1-w$. Pair reversal is automatic. Choose $L$
large enough for all the finitely perturbed lattice matrices to
be positive. For $d=3$ restrict the positive lattice part only.
The earlier restriction argument applies also to matrix weights.
Compress that part by cubature on labels and unit coupling
directions. The identity and stress tensor are unchanged.
For example one may impose separate sign changes of the external
fields by keeping the corresponding pair sectors separate.

For a full solution take any one diagonal four-point function.
A fixed spinning block at fixed $0<z<1$ grows at most
logarithmically as $w\uparrow1$. This follows from
\eqref{4.3} and \eqref{4.5} by summability at a
diagonal radius above $\sqrt{\rho(z)}$ and the bounded plane
spin. Its contribution to the left of \eqref{6.2}
therefore vanishes pointwise. In the crossed channel it vanishes
by its strictly positive twist. Subtract the prescribed stress
term from the direct side before applying the normal family
argument. The remaining nonnegative integer powers still have
the impossible limit \eqref{6.2}.

The upper bound follows by using the interpolation in
proposition~\ref{16} instead of the finite signed correction.
In the function whose Taylor polynomial is taken, multiply by
$1+t^2g^{(d)}_{d,2}(Z(r),Z(s))$, with
$r^2=(p+X)/(1+pX)$ and similarly for $s$. The square roots
positive at the center are regular on $|X|,|Y|<p$ and have
modulus below one. Thus the same Cauchy estimates apply.
The interpolant still has only even radial powers and the
weight bound is unchanged up to constants. The matrix $C$
dominates the outer product of the trace vector. Hence the same
exponential upper bound works for the mixed correction, preserving
the central entries in cubature. In four dimensions the lower
bound follows directly from \eqref{6.10} on each
diagonal, since the added twist is two.

In three dimensions the added twist is one. We give the extra
argument needed for the lower bound. On any diagonal keep the
stress block separate, writing
\[
 D(x,y)=t^2(1-L(x))^aL(y)^a
           g^{(3)}_{3,2}(L(x),1-L(y)),\qquad d_{ij}=[x^iy^j]D .
\]
Use \eqref{6.12} for the identity and lattice only.
Its coefficient bounds still hold, by positivity of this subset.
For $i+j\leq N/4$ the estimate \eqref{6.13} now holds
for $a_{ij}+d_{ij}-a_{ji}-d_{ji}$, since only lattice terms
of energy above $N$ have been removed. In particular
\[
 |d_{ij}-d_{ji}|\leq C M N^{q+1}2^{-\min(i,j)} .
\]
We show that the left side can be only polynomially small when
$j/i$ tends to a fixed number greater than one.

Put $X=1+x$, $Y=1+y$. In a neighborhood of this corner with
$|\arg X|,|\arg Y|\leq3\pi/4$, the plane expansion gives
\[
 D=c X^{1/2}Y^a\log(1/Y)
 +O\left(|X|^{1/2}|Y|^a
       (1+(|X|+|Y|)|\log |Y||)\right),\qquad c>0 .
\]
Indeed the only plane product with first exponent $1/2$ has
second exponent $5/2$ by the spin bound and lowest energy.
It has positive coefficient. Use the zero-balanced
hypergeometric logarithm of its second factor \cite{DLMF}.
All other first exponents are at least $3/2$.
For the sum of the remainders, $|\rho(L(x))|\leq C|X|$
and $1-|\rho(1-L(y))|\geq c'|Y|^{1/2}$.
In \eqref{4.5} the second hypergeometric factor after
removing its radial power is bounded by
$C(1+h+\bar h)^{1/2}(1+|\log |Y||)$ by the Euler integral.
After factoring out $|X|^{3/2}$, diagonal convergence absorbs
this polynomial loss by $|h-\bar h|\leq2$ and the remaining
geometric decay in $h$.

Here are details of coefficient extraction. Each variable ranges
over a disc of radius $1+\delta$ about zero indented at $-1$
by the indicated angle, for sufficiently small $\delta>0$.
The two radial maps and the logarithms are regular throughout
this product by the explicit fractional linear maps.
Deform each coefficient circle to the outer boundary and the two
rays of the indentation joined at distance $1/i$ or $1/j$
from its tip. On a ray at distance $u$ the modulus of the
coefficient kernel is at most $C e^{-c' i u}$ in the first
variable, and similarly in the second. Parts away from either tip
are exponentially suppressed. The other variable there costs at
most polynomial growth, by radial domination with its partner in
a compact subdisc and the same plane spin bound. Hence for
comparable $i,j$ the error above contributes
$O(i^{-3/2}j^{-a-1})$, by rescaling the two distances.
The main term separates. The binomial formula and its exponent
derivative give
\[
 d_{ij}=\frac{c(-1)^{i+j}i^{-3/2}j^{-a-1}}
                   {\Gamma(-1/2)\Gamma(-a)}
          \big(\log j+O(1)\big).
\]
For $j/i\to\lambda>1$ the leading logarithms do not cancel in
the difference since $\lambda^{-a-1}\ne\lambda^{-3/2}$.
Take $i=\lfloor N/(4(1+\lambda))\rfloor$ and
$j=\lfloor\lambda i\rfloor$. The preceding bound on the
difference forces $\liminf m_N^{1/N}\geq2^{1/(4(1+\lambda))}$.
Let $\lambda\downarrow1$. This proves the mixed lower bound.
\end{proof}

The spectral gap above this stress exchange is genuine. The
finite feasibility and nonexistence arguments also permit
finitely many additional fixed even-spin exchanges
of positive twist with pair matrices on the symmetric sector,
disjoint from the lattice and consistent with the assigned
external triples. The corollary imposes the scalar Ward matrix
visible to these pairs. It imposes no crossing equations with an
external stress tensor and no Ward action on the whole spectrum.

\subsection{Classification for six twist lattices}

The preceding example is part of a larger family. We can decide
the finite-to-full question on several entire lattices, including
the one starting at the four-dimensional current bound. Write
$S_T$ for all even spins with twists $2T+2\mathbb Z_{\geq0}$.

\begin{theorem}\label{19}
Let $d=4$, $1\leq T\leq6$ integral, and $a\geq1$. For normalized
positive scalar crossing on $S_T$ the following list is exhaustive.
\begin{enumerate}
\item If $a$ is an integer at least $T$, a full solution exists.
\item If $a\in\mathbb Z+1/2$ and $2a-3T\geq4$, every finite
order is feasible and no full solution exists. The minimum cost
in the sense of the infimum $m_N$ satisfies \eqref{6.11}.
\item In all other cases some finite derivative functional excludes
the target.
\end{enumerate}
The first two statements also hold in three dimensions.
In each of $d=3,4$ and for every integer $T\geq1$ there are
examples with the behavior in the second statement, with $a$
chosen sufficiently large in $\mathbb Z+1/2$.
\end{theorem}

\begin{proof}
For a full solution the normal family argument of \eqref{6.2}
requires integral $a$. Its limiting function vanishes to order at
least $T$ at zero, since the direct identity disappears in this
limit. Thus $a\geq T$. Conversely the Wick spectrum works.

First rule out a nonzero positive homogeneous solution in the
remaining cases of item 3. By proposition~\ref{17}
we need only consider $M'=2a-3T$ in $\{0,1,2,3\}$.
In fact the coefficient of $u^{M'}$ in $\mathcal P(u,v,1)$
must vanish. To see this, use the angular average in
proposition~\ref{12}. For $i+j+k=M'$ the contribution of
the monomial with these exponents is
\[
 (4r)^{2(T+i)}D_-^{2j-(T+M')} D_+^{2k-(T+M')}.
\]
At $r=R\uparrow1$ the absolute integral is
$O(1+|\log\delta|+\delta^{d-1-2(T+M')})$, $\delta=1-R$,
since at most one denominator is small. At $iR$ the term
with $i=M'$ has constant phase and magnitude after averaging
at least $c\delta^{1-2(T+M')}$. Every term with $i<M'$ is
$O(\delta^{1-2(T+i)})$, by the common modulus of $D_\pm$.
Thus $|A(iR)|\leq A(R)$ forces the asserted vanishing.
This argument also works in $d=3$.

For $M'=0,1$ this finishes the exclusion. For $M'=2$, only
$B\,\mathrm{sym}(1,1,0)$ remains, where $\mathrm{sym}$ sums
\emph{distinct} permutations of a monomial in three variables.
Here $T=1,3,5$. The leading scalar coefficient is $B$ and the
scalar coefficient at dimension $2T+4$ is
\[
 B\frac{T^2(T^2-32T+16)}{64(2T-1)(2T+1)} .
\]
They have opposite signs unless $B=0$.
For $M'=3$ the polynomial is
$B\,\mathrm{sym}(2,1,0)+C\,\mathrm{sym}(1,1,1)$.
At dimension $2T$ the scalar coefficient is $2B$.
Nonnegativity of the scalar coefficients at $2T+4$ and $2T+10$
respectively gives $C\leq U B$ and $C\geq V B$ with
\[
\begin{array}{c|ccc}
 T&2&4&6\\ \hline
 U&137/12&4873/700&10641/2156\\
 V&1625/84&2391/220&1835/252
\end{array}
\]
so $B=C=0$. All these finite coefficients can be computed by
triangular inversion. For one monomial use
$f=z^{T+i}(1-z)^{T-a+j}$, $g=f/z$. Expand $f,g$ as
$\sum c_h k_{2h}$ starting at their lowest powers, with $k_0=1$.
At $h\geq1$ subtract $c_h(h)_l^2/((2h)_l l!)$ from the
remaining coefficients at powers $h+l$, $l\geq1$.
The scalar contribution at $2T+2r$ is
$f_{T+r}g_{T+r-1}-g_{T+r}f_{T+r-1}$ in those coefficients.
This gives the signs above by \eqref{5.2}.
Theorem~\ref{6} now proves item 3.

We construct positive homogeneous solutions for item 2 at
the smallest permitted half-integer $a_T$ for each $T$.
For a triple $(i,j,k)$ let $\mathcal O_{ijk}$ be the sum of
$u^{i+j+1}v^{-i-1/2}$ over all six permutations of its three
positions, now \emph{including} repetitions. It has the required
symmetries at external dimension $3/2+i+j+k$.
The following combinations have strictly positive coefficients
on the entire four-dimensional lattice $S_T$.
\begin{equation}\label{6.16}
\begin{array}{c|c|l|r|rr}
 T&a_T&\text{combination}&D& n=n_0+2x&n=n_0+1+2x\\\hline
 1&7/2 &\mathcal O_{200}+\mathcal O_{110}&8&22&24\\
 2&11/2&\mathcal O_{310}+\mathcal O_{211}&12&30&37\\
 3&13/2&\mathcal O_{311}+\mathcal O_{221}&12&37&32\\
 4&17/2&\mathcal O_{421}+\mathcal O_{322}&16&65&76\\
 5&19/2&11\mathcal O_{422}+2\mathcal O_{332}&16&76&67\\
 6&23/2&\mathcal O_{532}+\mathcal O_{433}&20&112&127
\end{array}
\end{equation}

Here are the details for checking the table. Use the three
unordered pairs of positions in each descending triple as the
three pairs in \eqref{6.7}, retaining multiplicities and
adding the indicated combinations. The determinant derivation
still applies when entries coincide. There are no powers below
the stated minimum. Write $n_0=\max(0,T-2)$ and
$m=n+1+2y$. For $T=1$ one extra pair $(0,0)$ requires
\[
 F^0_{-1,0}(X)=-1,\qquad F^1_{-1,0}(X)=1/X .
\]
Indeed $M_{-1,0}$ is the arcsine average of $(x-1)P_k(x)$.
The Legendre three-term relation and the values of $b_k$
in appendix~\ref{app:A} give the formula.
Clear the denominator by multiplying the resulting polynomial
expression by $T_l=l(l+1)$ for the odd one $l$ of $m,n$
in this case only. The separate twist-two contribution at $n=-1$
has weight $2(\ell+1)b_\ell/C_\ell$, directly from
\eqref{6.4} on the lowest power, since the factor $k_0$ is one.

For the two progressions of $n$ in \eqref{6.16} the resulting
polynomials in $x,y$ have total degree at most the displayed $D$.
In fact if $b$ is the largest entry in a triple, the combined
degree before substituting the quadratic eigenvalues is at most
$2b-1$, plus one for the cleared denominator if present, by
\eqref{6.6}. The last two columns count the strictly positive
coefficients in \eqref{6.9} with $r+s\leq D$.
In each column the constant is positive and all other uncounted
coefficients vanish. An independent check computes the
determinants by the preceding triangular inversion on the nodes
$x+y\leq D$, then divides out the known positive normalization
in \eqref{6.8} and compares the polynomials. The degree
bound makes this a finite identity test. Normal convergence
follows as in lemma~\ref{15}.

One may multiply any of these solutions by the Wick function
of a positive integer external dimension. This increases the
external dimension by that integer while retaining positivity at
every old label, from the identity in the multiplier.
For completeness, products of the block sums used here are
positive by tensoring the two radial pair states. On the tensor
product use the diagonal conformal generators. Each level splits
orthogonally into translation images and primary complements.
Projecting the tensor product of the pair intertwiners onto
such a primary gives the scalar-scalar-primary three-point
structure for the sum of the external dimensions, by covariance.
Its contribution is the squared coefficient times the block,
by adjointness. Equivalently one can do this separately on each
pair of exchanged modules before summing. Energies add and
rotational spin is at most the sum of the constituent spins.
The ordinary powers also add and positivity precludes new powers
off the lattice. Convergence follows by the diagonal comparison.

Apply lemma~\ref{10} using, for instance, only the sublattice
of twists starting at $2(T+1)$. The correction, compression and
restriction argument after \eqref{6.9} gives exact finite
witnesses, also in $d=3$. For arbitrary $T$ use the $T$-th power
of the first combination in \eqref{6.16}. Each desired label
is present already at the lowest level in the product of one
twist-$2+2n$ primary of the desired spin and $T-1$ scalars of
dimension two. This gives minimum twist $2T$. If $T$ is even,
use $T-1$ copies and multiply by \eqref{5.6} at $p=3$
instead of the last copy, keeping the total external dimension
half-odd-integral. This last multiplier has a scalar at dimension
two and integer powers, and the same argument applies.

The lower bound \eqref{6.10} applies throughout.
For the upper bound, all six rows satisfy \eqref{6.14}
by their positive Newton constants. For $T=1$ the extra divisor
$l(l+1)$ for the odd index is absorbed by $b_l/C_l\asymp
4^{-l}(l+1)^{3/2}$. Multiplying by a Wick function keeps this
estimate. In the products for arbitrary $T$ one may use just the
lowest-level projection described above. The single spinning
factor has the prescribed spin and both indices shifted down by
$T-1$. The normalized leading angular polynomial is unchanged by
the other scalar factors, whose lowest weights are fixed and
positive. This gives \eqref{6.14} for all sufficiently
large $n$, which suffices by increasing $k$ in the interpolation.
Proposition~\ref{16} proves the upper bound in both dimensions.
\end{proof}

The four-dimensional classification uses the small-degree sign
exclusions as well as the positive constructions. Restriction
to three dimensions transfers the constructions. The signs
excluding a four-dimensional decomposition do not in general
exclude a three-dimensional one.

\section{Stability of inversion from the crossing residual}\label{sec:7}

\subsection{A norm obstruction even at a unique solution}

Let $K$ be a compact neighborhood of the symmetric point on which
the direct and crossed radial moduli are at most $r<1$. Use the
supremum norm there for the crossing difference, with any fixed
bounded kinematic prefactors. Take a fixed unbounded discrete list
of locally finite labels and, for $r<R<1$, the coefficient norm
\begin{equation}\label{7.1}
 \|\delta p\|_X=\sum_i W_R(\lambda_i)|\delta p_i| .
\end{equation}
In this topology a lower bound on the linearized equation fails
already on weight variations.

\begin{proposition}\label{20}
The linear map from \eqref{7.1} to the crossing difference on $K$
is compact. It has no bounded inverse on its image on any
infinite-dimensional closed subspace. On a positive infinite
support no local Lipschitz estimate of the coefficient distance
by the residual in this norm holds, even at the unique Wick solution
under the full twist bound.
\end{proposition}

\begin{proof}
A unit coordinate vector divided by $W_R$ maps to a function of
norm at most $C_K(r/R)^{\Delta_i}$. Cutting off in $\Delta$ gives
finite-rank approximants converging in operator norm for a locally
finite list. A compact operator bounded below on a closed subspace
would make its unit ball compact. Finally positive increases of
individual weights by arbitrarily small multiples of these same
vectors are admissible variations. The residual is exactly linear
in them. Taking a sequence of higher labels proves the last claim.
\end{proof}

Here the list is locally finite. Removing a finite number of
linear constraints or gauge directions cannot cure this compact
operator obstruction. At a finite derivative order one can even
annihilate every tested coordinate by a signed variation on more
positive atoms than there are tests, scaling to keep positivity.
Such a direction need not integrate to a full deformation. On the
other hand, $G_{{\rm W},a}+\lambda G_{\rm h}$, $\lambda>0$, is a
genuine continuous family of different solutions of the unrestricted
equations in theorem~\ref{13}. These statements concern the
scalar data.

\subsection{When a residual is an existence certificate}

We spell out a conditional criterion to distinguish which operator
estimates a proof for unknown data would require. For separated
multiplets a possible local chart uses $\Delta_i=\Delta_i^0+
\eta_i x_i$ with bounded $x_i$ and scales $\eta_i$ less than the
distance to forbidden endpoints and a quarter of adjacent
same-spin gaps. Fixed short representations have no such coordinate.
A positive scalar weight can be written $p_i^0\exp y_i$ with
bounded real $y_i$. For a cluster of $k_i$ equal-dimension
primaries with given quantum numbers use a symmetric dimension
matrix $D_i$ and a real coupling matrix $V_i$ with $k_i$ columns.
A block contribution is $V_i g(D_i)V_i^{\rm T}$ by spectral
calculus. Simultaneous transformations
\[
 D_i\mapsto O_iD_i O_i^{\rm T},\qquad V_i\mapsto V_i O_i^{\rm T}
\]
leave it invariant. Tensor indices of other three-point data must
transform together. This chart permits splitting a degeneracy
without differentiating sorted eigenvalues. It yields positive
matrix residues. It requires fixed maximal ranks and a separate
treatment of collisions and zero weights if they are admitted.
External field signs and orthogonal bases of equal representations
must also be fixed or divided out.

For example use the supremum norm of the scaled dimension variations
and the relative weights, and for the matrix chart the supremum of
$\|\delta V_i\|_{\rm F}/v_i$ with chosen $v_i>0$ and
$\|V_i^0\|_{\rm F}\leq v_i$. A sufficient analytic test on a ball
is to enclose each variable dimension in a complex disc of radius
$2\eta_i$ with no block pole, and to check
\begin{equation}\label{7.2}
 \sum_i v_i^2\sup_{|\lambda-\Delta_i^0|\leq2\eta_i}
             \|g_{\lambda,\ell_i}\|_Y<\infty .
\end{equation}
Include the crossed kernels and all variable prefactors in the
test. For scalar weights use $v_i^2=p_i^0$. On smaller balls
operator-valued Cauchy estimates give two derivatives with summable
bounds. For a degenerate cluster expand about
$\Delta_i^0\mathbf1$ as a matrix power series, bounding products
by operator norms. To certify global OPE convergence one checks
the corresponding real absolute bounds on each compact radial
domain, or invokes a separate reconstruction argument. Choose
a Banach target $Y$ of analytic residuals whose zero imposes all
the equations, for instance a closed subspace of the bidisc
algebra of crossing differences. It must carry the norm used
in the inverse test. A norm on just finitely many coordinates
cannot serve this purpose.

On a regular slice for the stated equivalences, let
$\mathcal F:X\to Y$ be continuously differentiable near $D_0$.
Suppose $B:Y\to X$ is bounded and injective, the closed radius
$R_0$ ball is admissible, and
\begin{equation}\label{7.3}
 \|B\mathcal F(D_0)\|\leq\epsilon,\quad
 \sup_{\|D-D_0\|\leq R_0}\|I-BD\mathcal F(D)\|\leq\kappa<1,
 \qquad \epsilon\leq(1-\kappa)R_0.
\end{equation}
Then $D\mapsto D-B\mathcal F(D)$ contracts the ball into itself,
and injectivity makes its unique fixed point an exact solution
at distance at most $\epsilon/(1-\kappa)$. The supremum can be
bounded by the defect at the center plus a second-derivative
bound times $R_0\|B\|$. In particular a tail approximation must
bound this operator defect as well as the residual. This is the
usual rigorous contraction method \cite{Rump,EKR}. If $B$ has a
kernel, the remaining residual components need independent
verification.

For local uniqueness alone it suffices that
$\|D\mathcal F(D_*)h\|\geq c_0\|h\|$ at an exact solution
and the derivative vary by at most $c_0/2$ on a convex neighborhood.
Integration on segments gives a lower Lipschitz bound $c_0/2$.
A bounded right inverse instead gives a split surjection and
a local solution manifold modeled on the kernel, by the implicit
function theorem. In the absence of surjectivity, a proposed
kernel vector $h$ on a twice differentiable solution curve must
at least satisfy
\[
 D^2\mathcal F(D_*)[h,h]\in\operatorname{ran}D\mathcal F(D_*).
\]
This follows by differentiating twice. Exactly marginal directions
in a physical conformal manifold concern actual families of
consistent theories modulo equivalences \cite{Komargodski}.
They cannot be inferred just by counting kernel vectors of one
four-point equation.

\section{Conclusion}\label{sec:8}
The mass at the symmetric point distinguishes a compact
sequence of finite data from the witnesses constructed in
theorem~\ref{14}. In the latter case even the infimum over
all exact witnesses grows exponentially. The closed support
and the fixed coefficient of the identity survive unchanged
as the order grows.

A homogeneous solution prevents the uniform bound of
theorem~\ref{6}. Its existence alone does not imply failure
of normalized crossing. In our example one needs both a
positive supply of finite corrections and a separate
lightcone obstruction to the full equation. The recovery of
a solution on a prescribed support also requires the
shortening condition \eqref{2.4}. Even when the solution
is unique, inversion in a stronger norm can fail as in
proposition~\ref{20}.

\appendix

\section{Arithmetic of the scalar counterexamples}\label{app:A}
\subsection{Signs of the homogeneous coefficients}
For \eqref{6.9} one checker uses the displayed finite
differences, the other expands \eqref{6.7} and converts
$x^k$ by the Stirling numbers of the second kind multiplied by
the basis factorial. As an independent normalization check, the
coefficients through bidegrees $(15,15)$ after multiplying by
$(z-w)/(zw)$ agree by direct hypergeometric expansion. In
\eqref{6.8} one can use
$b_{2l}=\binom{2l}l^2/16^l$ and $b_{2l+1}=(2l+1)^2 b_{2l}$,
from the Gegenbauer generating function.

\subsection{Interval witnesses for the four-dimensional examples}

Here are finite certificates independent of the abstract spanning
argument. Use odd coefficients in $x=2z-1,y=2w-1$ through order
$N$ with the first index at least the second. Put
$h=(\Delta+\ell)/2$, $g=(\Delta-\ell-2)/2$ and
\begin{equation}\label{A.1}
 V_{h,k}=\sum_{m=0}^\infty
 \frac{(h)_m^2}{2^m(2h)_m m!}\binom{h+m+1-a}{k}.
\end{equation}
With generating series $V_h$, the block contribution to $H$ with
weight $p_\lambda$ is, by \eqref{5.2},
\[
 X_\lambda\,\frac{V_h(x)V_g(y)-V_h(y)V_g(x)}{x-y},
 \qquad X_\lambda=\frac{p_\lambda\,2^{-\Delta}}{\ell+1}.
\]
All error bounds below refer to this scaled system. Compute
\eqref{A.1} for $0\leq m<640$ by rational operations rounded
outward on the grid $2^{-512}\mathbb Z$. For $m\geq640$,
$-1/2<h\leq40$, $h\ne0$, $k\leq32$ and $a=3/2$ or $15/2$, the
absolute successive ratio is at most
\[
 \frac{(17/16)^2}{2(1-640^{-2})}\frac{633}{601}<3/4 .
\]
The second factor bounds the ratio of binomials since
$m+h+1-a\geq633$. Bound the omitted tail by four times the
absolute first omitted term. The identity coefficients are exact
dyadics. Division of the antisymmetric determinant by $x-y$
uses telescoping sums. Independent proposals for the weights and
inverse use 512-bit ball arithmetic and the hypergeometric
differential equation. Only their stored 320-bit dyadic values
and the independent interval checks enter the proof.

Let $A$ be the square matrix of corrected columns and $B$ the
proposed inverse. An interval upper bound
$\|I-BA\|_\infty<1/2$ gives $\|A^{-1}\|_\infty\leq2\|B\|_\infty$.
With residual $d$ at a trial center the correction is bounded
componentwise in maximum norm by $2\||B|\,|d|\|_\infty$, or
by the inverse norm times the residual bound. This gives a unique
exact correction on those columns. The table lists exponents
$k$ of upper bounds $2^k$.
\begin{table}[ht]
\centering
\small
\begin{tabular}{lrrrrrrr}
\hline
Support & $N$ & rows & radius & residual & defect & inverse & error\\\hline
Strict twist &31&136&$-307$&$-246$&$-242$&11&$-243$\\
Scalar pole  &31&136&$-272$&$-247$&$-242$&9&$-245$\\
Square grid  &21&66 &$-361$&$-270$&$-266$&8&$-268$\\
Closed lattice &31&136&$-311$&$-212$&$-246$&42&$-171$\\\hline
\end{tabular}
\caption{Integer interval enclosures. Radius refers to a scaled matrix
entry, on the corrected columns for the last row. Error bounds
the distance from the proposed center to an exact solution.
The square grid has negative weights.}\label{tab:1}
\end{table}

In the first two rows take $\Delta=3+2n+\ell$ at
$n+\ell/2\leq18$ with the replacements in
theorem~\ref{11}, using $\epsilon=2^{-62}$.
The first 136 labels, $n+\ell/2\leq15$, are corrected and the
other 54 are fixed. All 190 scaled weights are at least
$2^{-109}$. For comparison take the unmodified grid
$n+\ell/2\leq10$ with 66 columns. Its unique solution has ten
negative weights, indices 45 through 54 starting at zero, ordered
by increasing dimension and then spin. The absolute scaled weights
are at least $2^{-60}$. This excludes only that square support.

For the closed example truncate $Q$ in \eqref{6.3} at
$\Delta\leq512$ and multiply by $2^{162}$. There are 32385
labels, up to spin 506. On $|x|,|y|\leq1/4$ both radial moduli
are below $1/4$ since $Z(1/4)=16/25>5/8$ and the $\rho$ series
has nonnegative coefficients. Also $Q$ at $Z(1/2)=8/9$ is at
most $6\cdot9^9<2^{32}$, and the prefactor is bounded by
$(4/3)^{15}<2^7$. Thus the omitted scaled jet through order
31 is bounded by $2^{162+39-512}4^{31}=2^{-249}$.
Let $y_0=-J_{31}(1)$ in this coordinate basis. Add the trial
correction $B y_0$ to the first 136 scaled weights, those with
$\Delta\leq36$. The last row includes the above tail. The entire
required correction from the unperturbed scaled truncation is
bounded by $2^{76}$, with a positive reserve of at least $2^{80}$
on each corrected column after correction. All other weights are
strictly positive by \eqref{6.8}. The exact finite residual
after the correction in each positive example is zero. Nothing
in the interval calculation alone asserts feasibility beyond
the displayed order.

\end{document}